\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xurl,xcolor}

\usepackage[colorlinks=true, linkcolor=blue, citecolor=blue, urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\one}{\mathbf 1}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Adv}{\operatorname{Adv}^{\pm}}
\newcommand{\MPV}{\operatorname{MPV}}
\newcommand{\bdeg}{\widetilde{\deg}_{\mathrm{bd},1/3}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\T}{\mathsf T}
\newcommand{\Yes}{\mathsf{yes}}
\newcommand{\No}{\mathsf{no}}
\newcommand{\eps}{\varepsilon}
\newcommand{\TV}{d_{\mathrm{TV}}}

\DeclareMathOperator{\rank}{rank}
\allowdisplaybreaks[2]
\title{An Optimal Quantum Query Lower Bound\\
for Matrix-Product Verification}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{September 20, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that deciding whether $AB=C$ for three $n\times n$ matrices
has bounded-error quantum query complexity $\Omega(n^{5/3})$ in the
exact whole-entry query model, over every fixed nonzero associative
ring with identity. Our lower bound matches the Buhrman--\v Spalek
quantum-walk upper bound, establishing its optimality.
\end{abstract}

\section{Introduction}\label{sec:intro}

Matrix-product verification asks whether $AB=C$ without computing the
product. Freivalds's randomized test uses $O(n^2)$ field operations
\cite{freivalds}. We prove that the $O(n^{5/3})$ quantum query bound
is optimal over every fixed nonzero associative ring with identity,
combining a common source-hardness mechanism with distinct finite-field
and integer masking constructions.

Our main idea is residual transfer: after averaging a bounded function
of coordinate degree $L$ over factors with fixed residual $AB-C$,
we approximate its residual dependence by a sum of terms, each
supported on $O(L/n)$ rows and columns.
Equality-matrix substitution then transfers element-distinctness
hardness. Over finite fields the constants are uniform in the field
size; over the integers the hard instances have $O(n)$-bit entries.
The bound also holds for the negative-weight adversary and under the
promise that at most one entry of $C$ is wrong. Over finite fields and
finite integer boxes, it also holds on average under a balanced
distribution on exact products and products with one uniformly located
unit error.

\paragraph{Related work.}
Buhrman and \v Spalek \cite{bs} improved an unpublished
$O(n^{7/4})$ algorithm of Ambainis, Buhrman, H\o yer, Karpinski, and
Kurur to $O(n^{5/3})$ queries. Their stored-submatrix query algorithm
works over rings. Their original time-efficient analysis is stated
for integral domains \cite{bs}; extensions to rings are discussed
in \cite{kotharinayak}.
They proved an $\Omega(n^{3/2})$ lower bound over $\F_2$ by embedding
an OR of parities; this exponent also extends to nonzero unital rings
\cite{kotharinayak}. They asked whether it could be improved and
whether a single wrong entry is harder to detect
\cite[Section~6.3]{bs}. Their algorithm builds on quantum walks
\cite{ambwalk,szegedy,mnrs}.

Positive-weight adversaries encounter a certificate barrier:
every such bound for a total function is at most
$\sqrt{C_0(f)C_1(f)}$ \cite[Theorem~3.2]{spalekszegedy}.
Here a NO input has a certificate consisting of one row of $A$, one
column of $B$, and the corresponding entry of $C$, whereas all $3n^2$
entries form a YES certificate. Thus $C_0(f)\le2n+1$ and
$C_1(f)\le3n^2$, giving an $O(n^{3/2})$ barrier. Our proof uses real
coordinate-degree lower bounds \cite{beals,aaronsonshi,ambainis}
and negative-weight adversaries \cite{hls,lmrrs}.
Bun and Thaler \cite{bunthaler} construct explicit dual polynomials
for collision and element distinctness; Belovs \cite{belovs}
converts dual witnesses directly into adversaries.
We use a finite linear program for the exact dual correction and
give its assignment-isometry specialization explicitly.

The integer argument also uses geometry of numbers: Ball's
cube-slicing theorem \cite{ball,mr}, the kernel-covolume identity,
and Minkowski's second theorem \cite[Section~2]{ahl}.
Rectangular-unimodular density results \cite{mw} suggest the
surjectivity step, but a finite prime sieve and quantitative short-lift
estimate are needed here to obtain an explicit $O(n)$-bit hard
restriction. Boolean OR--AND matrix multiplication is a different
problem \cite{childskimmelkothari,kotharinayak}; none of our ring
reductions identifies it with ordinary multiplication.

\subsection{Exact entry access}\label{sec:model}

Throughout, $[n]=\{1,\ldots,n\}$, all logarithms are natural unless
marked $\log_2$, and products use the indicated order
$(AB)_{ij}=\sum_k A_{ik}B_{kj}$. A ring is fixed, associative, and has
identity $1_R\ne0$, unless a different hypothesis is stated.
Let $\MPV_R(A,B,C)=\one[AB=C]$. For the addressed list $z$ of the
$3n^2$ entries, the exact-value oracle is
\begin{equation}\label{eq:oracle}
 O_z|t,b,w\rangle=|t,b+z_t,w\rangle,\qquad
 t\in[3n^2],\quad b\in R .
\end{equation}
The response register is $\ell_2(R)$, with basis indexed by ring
elements. Translation is unitary, and conjugating by $b\mapsto-b$
implements the inverse oracle. A controlled query can be simulated
with two queries: read the addressed value into a clean response
ancilla, add it to the original response register conditional on the
control, and erase the ancilla with an inverse query. Consequently,
three separate entry oracles and this addressed oracle are equivalent
up to a constant factor.

Algorithms are finite query circuits with input-independent
unitaries and a final measurement. Finite-outcome intermediate
measurements and classically controlled stopping are also allowed,
with a finite history tree and a worst-case query cap.
Exact arithmetic and equality
tests between queries have no query cost. The worst-case query count
of such an algorithm is the maximum number of queries along any
history that occurs with positive probability on some required input.
The notation $Q_{1/3}$ denotes the least worst-case query count of an
algorithm with success probability at least $2/3$ on every required
input. For a promise algorithm with worst-case cap $T$, halt with an
arbitrary output immediately before any attempted $(T+1)$st query.
This retains all intervening gates and measurements and makes acceptance
defined and bounded on all oracle inputs without changing promised behavior.
On a finite restriction, the usual XOR oracle for fixed-length entry
labels simulates \eqref{eq:oracle} with two queries: write the label
into a clean ancilla, translate the original response register by the
decoded value, and erase the label. The same construction implements
an inverse or controlled query and allows an arbitrary original
response register. For infinite rings this is an ideal exact-value
model: $\ell_2(R)$ may be nonseparable, and no finite-qubit,
finite-time, or finite-precision implementation is asserted.
The algorithms never require a uniform superposition over $R$.

All lower bounds have finite support. For any finite product domain
$\Omega=\prod_t\Sigma_t$, let $V_L(\Omega)$ be the real span
of functions depending on at most $L$ entry coordinates. This is
equivalently degree at most $L$ in the one-hot indicators
$\one[z_t=a]$. The bounded approximate coordinate degree $\bdeg(f)$
is the least such degree of a real function $p$ satisfying
$0\le p\le1$ on the entire product domain and
$|p-f|\le1/3$ on every required input. Function sup norms are taken over that
entire domain, including off-promise inputs.
This degree is not algebraic degree over the underlying ring.
The finite negative-weight adversary value is defined in
Section~\ref{sec:adv}; for infinite $R$, $\Adv(\MPV_R)$ denotes its
supremum over finite restrictions.

\subsection{Main results}\label{sec:results}

\begin{theorem}[Optimal query complexity over unital rings]\label{thm:main}
For every fixed nonzero associative ring $R$ with identity, in the
exact whole-entry model,
\[
 \Adv(\MPV_R)=\Omega(n^{5/3}),\qquad
 Q_{1/3}(\MPV_R)=\Theta(n^{5/3}).
\]
The lower bound is witnessed on a finite restriction. The implicit
constants are absolute: they depend neither on $n$ nor on $R$.
\end{theorem}

The query-complexity assertion is proved in Section~\ref{sec:rings},
completing the main lower-bound argument. The adversary assertion is
proved separately in Section~\ref{sec:ring-strong}, after the stronger
finite-domain bounds have been established.

The two arithmetic ingredients have stronger quantitative statements.
For a finite field put $\Omega_{n,q}=(\F_q^{n\times n})^3$.
In both settings write $f(A,B,C)=\one[AB=C]$.

\begin{theorem}[Finite fields, uniformly in field size]\label{thm:finite}
There are absolute $c>0$ and $n_0$ such that for every finite field
$\F_q$ and $n\ge n_0$,
\[
 \bdeg(f|_{\Omega_{n,q}})\ge c n^{5/3},\qquad
 Q_{1/3}(f|_{\Omega_{n,q}})=\Theta(n^{5/3}).
\]
All constants are independent of $q$, which may grow with $n$.
\end{theorem}

\begin{theorem}[Integers with linear entry bit length]\label{thm:integer}
There are absolute $c,b>0$ and $n_0$ such that for every $n\ge n_0$
there is a finite product restriction $\mathcal X_n$ of integer
matrix triples, with at most $bn$ bits per entry, for which
\[
 \bdeg(f|_{\mathcal X_n})\ge c n^{5/3},\qquad
 Q_{1/3}(f|_{\mathcal X_n})=\Theta(n^{5/3}).
\]
Thus the lower bound already holds on hard instances with $O(n)$-bit
entries. The explicit boxes and a uniform extension to larger boxes
are given in Section~\ref{sec:integer}.
\end{theorem}

Let $E_{ij}$ have entry $1$ at $(i,j)$ and zero elsewhere, interpreted
in the stated arithmetic domain.
\begin{theorem}[Adversary, singleton, and distributional bounds]\label{thm:strong}
In both settings of Theorems~\ref{thm:finite} and~\ref{thm:integer},
the negative-weight adversary bound is $\Omega(n^{5/3})$, also under
the promise
\[
 AB-C\in\{0\}\cup\{E_{ij}:i,j\in[n]\}.
\]
The same query and adversary lower bounds hold for the larger promise
that at most one entry is wrong.

For the finite-field case, choose $A,B$ independently and uniformly.
For the integer case, use the integer width $H$ specified in
Section~\ref{sec:integer} and choose all factor entries independently
and uniformly from $[-H,H]\cap\Z$. With probability $1/2$ set $C=AB$;
otherwise choose $(i,j)$ uniformly and set $C=AB-E_{ij}$.
Average success at least $2/3$ under this balanced distribution
requires $\Omega(n^{5/3})$ queries for algorithms with a worst-case
query cap. Constants are uniform in $q$. All integer assertions also
hold uniformly over the larger-box family defined in
Section~\ref{sec:integer}.
\end{theorem}

In particular, Theorem~\ref{thm:main} applies to every field and to
$\Z,\mathbb Q,\R,\C$, with exact entry access as defined above.
The bit-length claim concerns
the hard restriction, not a bit-time upper bound. For singleton
residuals in composite characteristic, see Section~\ref{sec:ring-strong}.

\paragraph{Our proof strategy.}
The common mechanism averages $p(A,B,AB-D)$ while retaining the
residual $D$. It maps bounded coordinate degree $L$ to dependence
on at most $K=O(L/n)$ rows and columns per residual Fourier term,
with exponentially small uniform error. Substituting
$D_{ij}=\one[x_i=y_j]$ gives source degree at most $2K$.
A balanced split of an element-distinctness instance forces
$K=\Omega(n^{2/3})$, hence $L=\Omega(n^{5/3})$.
This proves the general-input lower bound without an adversary
construction.

The two arithmetic constructions of residual transfer use different tools.
Over finite fields, character orthogonality and random systematic-code
distance give exact one-sided support restrictions. Over the integers,
a prime sieve and short lattice lifts make low-coordinate observations
nearly invariant under residual shifts. A signed correction applied
to each row before tensoring turns this into an exact support
restriction without paying a whole-input decomposition norm.
In both cases, two separate factor averages are combined by a
controlled row projection; the factors are never jointly conditioned.
Entry-local encodings then transfer the lower bounds to every nonzero
unital ring. Together with the stored-submatrix quantum walk, this
completes the universal-ring query bound before the stronger
conclusions are considered.

For the stronger conclusions, a collision sample produces a uniform
zero-versus-singleton gap test. It controls one explicit signed seed;
a finite LP corrects its low-degree moments, and the assignment
isometries of \cite{belovs} specify a negative-weight adversary.
The construction is finite but not claimed to be computationally
efficient. These averaging steps act on bounded functions and are
not query-preserving algorithmic reductions. The same ring encodings
subsequently transfer the finite adversary witnesses.

The transfer framework also yields $\Theta(ks^{2/3})$ queries for
$s$-by-$k$ times $k$-by-$s$ verification when $k\ge s$, matching
the rectangular upper bound of~\cite[Section~6.1]{bs}.

\paragraph{Organization.}
Section~\ref{sec:framework} gives the common framework;
Sections~\ref{sec:finite} and~\ref{sec:integer} supply its arithmetic
ingredients. Section~\ref{sec:rings} completes the universal-ring
query bound. Section~\ref{sec:strong} then proves the stronger
distributional, singleton, and adversary bounds, and
Section~\ref{sec:variants} treats rectangular verification and
localization.

\section{The common residual-transfer framework}\label{sec:framework}

The framework in this section has no field-specific hypothesis.
Its input is a uniform approximation of residual averaging by functions
with restricted row and column support. Sections~\ref{sec:finite}
and~\ref{sec:integer} verify that input by different arguments.

\subsection{Finite alphabets and polynomial degree}

Fix a finite product domain $\Omega=\prod_{t=1}^{3n^2}\Sigma_t$ and
a predicate $f:\Omega\to\{0,1\}$. A partial assignment $\alpha$ fixes
values of some input coordinates; $|\alpha|$ is their number and
$z\sim\alpha$ means agreement. The empty assignment is allowed.
Abbreviate $V_L(\Omega)$ to $V_L$ when the domain is specified.

\begin{lemma}[Coordinate-degree filtration]\label{lem:degree}
The space $V_L$ is the real span of indicators
$\one[z\sim\alpha]$ with $|\alpha|\le L$, and is exactly the space
of one-hot polynomial functions of degree at most $L$ on valid
alphabet inputs. Fixing coordinates cannot increase this degree.
\end{lemma}
\begin{proof}
Any function depending on coordinates $U$ has the assignment expansion
\[
 F(z)=\sum_{a\in\prod_{t\in U}\Sigma_t}
 F(a)\prod_{t\in U}\one[z_t=a_t].
\]
Conversely, products of one-hot indicators vanish when inconsistent
and otherwise reduce to an assignment indicator. Fixing coordinates
turns their indicator factors into constants.
\end{proof}

\begin{lemma}[Acceptance degree on finite restrictions]\label{lem:polynomial}
A $T$-query algorithm in the model of Section~\ref{sec:model} has
a globally $[0,1]$-valued acceptance function in $V_{2T}$ on every
finite product restriction, also with infinite-dimensional workspace.
\end{lemma}
\begin{proof}
On the restriction, the oracle and its inverse are finite sums
\[
 O_z^{\pm1}=\sum_t\sum_{a\in\Sigma_t}
              \one[z_t=a]\,|t\rangle\langle t|\otimes\tau_{\pm a},
\]
with identities on the remaining registers, where $\tau_a$ is
translation by $a$. Induction on queries expresses the final state
as a finite sum of indicator monomials of degree at most $T$ times
fixed Hilbert-space vectors. For the fixed acceptance effect $M$,
the probability $\langle\psi_z,M\psi_z\rangle$ is a real polynomial
of degree at most $2T$. Its range is $[0,1]$ on all valid oracles.
This is the finite-alphabet polynomial method
\cite{beals}, \cite[Lemma~2.2]{ambainis}; no scalar coordinate basis
for the workspace or infinite-domain averaging is needed.

For a finite adaptive history tree, apply the same induction to the
unnormalized state along each history, including its fixed measurement
operators. By retaining ancillary registers, initial states and
measurement instruments may first be purified, so that each branch
is represented by one fixed linear operator.
A history with $t\le T$ queries has state degree at most
$t$ and acceptance contribution of degree at most $2t$.
Summing the finitely many accepting histories gives the same bound
$2T$. No translation-invariant dummy response state or physical
implementation of a controlled oracle is assumed.
\end{proof}

We use the collision and element-distinctness degree bounds of Aaronson
and Shi \cite{aaronsonshi} in the polynomial formulation of
\cite[Definition 2.1 and Theorem 2.3]{ambainis}. Fix $0<\eps<1/2$ and
let $N$ be even. If $M\ge3N/2$, every real polynomial in the one-hot
indicators $\one[u(i)=j]$ that lies in $[0,1]$ on all maps
$u:[N]\to[M]$, is at least $1-\eps$ on injective maps and at most
$\eps$ on exactly two-to-one maps has degree $\Omega(N^{1/3})$. Every
polynomial with the same global range bound that is at least $1-\eps$
on injective maps and at most $\eps$ on all non-injective maps has
degree $\Omega(N^{2/3})$ when $M\ge N$;
\cite[Theorem 2.3]{ambainis} states this for $M=\Omega(N^2)$, and
\cite[Theorem 3.1]{ambainis} transfers the degree to every $M\ge N$.
We use the element-distinctness bound with $M=4N^2$. The implied
constants depend only on $\eps$. Crucially,
boundedness is required on all legal maps, including off-promise maps,
but not on invalid one-hot encodings.

\subsection{Residual support and the transfer hypothesis}

Let $\mathcal D_n=\{0,1\}^{n\times n}$ and define $\mathcal W_K$ as
the real span of functions depending only on $D[I,J]$, where
$I,J\subseteq[n]$ and $|I|,|J|\le K$. Equivalently, $\mathcal W_K$
is spanned by the Boolean characters
\[
 \chi_S(D)=(-1)^{\sum_{(i,j)\in S}D_{ij}}
\]
whose supports meet at most $K$ rows and at most $K$ columns.
Indeed every function on a rectangle has a Boolean Fourier expansion
supported in that rectangle, and every such character depends on its
row-by-column rectangle. In particular, constants belong to
$\mathcal W_K$. This support description, rather than a choice of
field character, is the common interface.

For each $D\in\mathcal D_n$, let $\mu_D$ be a probability measure
on $\Omega$ supported on inputs satisfying $f(z)=\one[D=0]$, and put
\[
 (\mathcal Rp)(D)=\E_{z\sim\mu_D}p(z).
\]
Thus $\mathcal R$ preserves constants and maps $[0,1]$-valued
functions to $[0,1]$-valued functions.
In the applications, $\mu_D$ is the law of $(A,B,AB-D)$ for the
stated factor distribution. A Boolean residual is interpreted through
the distinct ring elements $0,1$; integer multiplication is unchanged.

\begin{definition}[Transfer hypothesis]\label{def:transfer}
For every fixed $a>0$ and all sufficiently large $n$, suppose that,
simultaneously for all integers $0\le L\le an^{5/3}$, there is a real linear map
\[
 \mathcal H_L:V_L\longrightarrow\mathcal W_{\lfloor16L/n\rfloor}
\]
such that
\begin{equation}\label{eq:abstract-transfer}
 \norm{\mathcal Rp-\mathcal H_Lp}_\infty
       \le \xi_{n,L}\norm p_\infty,\qquad
 0\le\xi_{n,L}\le e^{-cn}
\end{equation}
for a constant $c>0$ independent of $a$, $L$, and $p$; the threshold
on $n$ may depend on $a$. The domain norm is on all of $\Omega$ and the
output norm on all of $\mathcal D_n$.
When the construction has auxiliary parameters, the constants and
thresholds must be uniform in those parameters for uniform conclusions.
\end{definition}

\begin{corollary}[Normalization]\label{cor:normalize}
Suppose Definition~\ref{def:transfer} holds. For $p\in V_L$ with
$0\le p\le1$, write $g=\mathcal Rp$, $h_0=\mathcal H_Lp$,
$\xi=\xi_{n,L}$, $K=\lfloor16L/n\rfloor$, and set
\begin{equation}\label{eq:normalize}
 h=\frac{h_0+\xi}{1+2\xi}.
\end{equation}
Then $h\in\mathcal W_K$, $0\le h\le1$, and
$\norm{h-g}_\infty\le2\xi/(1+2\xi)$. For any probability measure
$\nu$ on residuals,
\begin{equation}\label{eq:gaptransfer}
 h(0)-\E_\nu h(D)
 \ge \frac{g(0)-\E_\nu g(D)-2\xi}{1+2\xi}.
\end{equation}
\end{corollary}
\begin{proof}
All pointwise inequalities here and below are on the indicated finite
domain. Since $g\in[0,1]$ and $\norm{h_0-g}_\infty\le\xi$, the range of
$h_0$ is contained in $[-\xi,1+\xi]$. The constant function belongs
to $\mathcal W_K$, so the normalization preserves the support restriction.
Moreover,
\[
 h-g=\frac{h_0-g+\xi(1-2g)}{1+2\xi},
\]
which proves the uniform estimate. In a difference of two expectations
the added constant cancels, and the two errors are each at most $\xi$;
this proves \eqref{eq:gaptransfer}.
\end{proof}

\subsection{Equality substitution and element distinctness}

For source lists $x,y\in[M]^n$, put
\[
 D(x,y)_{ij}=\one[x_i=y_j]\in\{0,1\}.
\]
Source labels do not need to embed in the target ring.

\begin{lemma}[Degree of the pullback]\label{lem:pullback}
For $h\in\mathcal W_K$, the function $h(D(x,y))$ has one-hot
source-coordinate degree at most $2K$. If $0\le h\le1$ on
$\mathcal D_n$, the same bounds hold for all list pairs, including
lists with internal repetitions.
\end{lemma}
\begin{proof}
Each function of $D[I,J]$ becomes a function only of the labels
$x_i$, $i\in I$, and $y_j$, $j\in J$. Their number is at most $2K$,
so Lemma~\ref{lem:degree} gives the degree bound term by term.
Every list pair produces a Boolean residual, which proves boundedness.
\end{proof}

\begin{lemma}[Source hardness]\label{lem:source}
If $h\in\mathcal W_K$, $0\le h\le1$, $h(0)\ge0.98$, and
$h(D)\le0.02$ for every nonzero $D\in\mathcal D_n$, then
$K\ge c_1n^{2/3}$ for an absolute constant $c_1>0$ and every $n\ge1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pullback}, on source lists $x,y\in[M]^n$,
$h(D(x,y))$ is a degree-at-most-$2K$ approximant to the predicate
that the lists share no value. Take
$M=16n^2=4(2n)^2$. For $z\in[M]^{2n}$ and a permutation $\sigma$ of
$[2n]$, put $x^\sigma=(z_{\sigma(1)},\dots,z_{\sigma(n)})$ and
$y^\sigma=(z_{\sigma(n+1)},\dots,z_{\sigma(2n)})$, and define
\[
 F(z)=\E_\sigma\,h\bigl(D(x^\sigma,y^\sigma)\bigr),
\]
the average over a uniformly random permutation $\sigma$. Each
indicator $\one[x^\sigma_i=a]$ is the single one-hot indicator
$\one[z_{\sigma(i)}=a]$ of $z$, and the positions
$\sigma(1),\dots,\sigma(2n)$ are distinct, so for each fixed $\sigma$
the summand has degree at most $2K$ in the one-hot indicators of $z$.
The law of $\sigma$ does not depend on $z$, so $F$ has degree at most
$2K$ and takes values in $[0,1]$.
All-distinct inputs give $F\ge0.98$. If the
input has a repeated value, fix one equal pair of distinct positions.
The two positions land in different lists with probability
\[
 2\,\frac{n}{2n}\,\frac{n}{2n-1}=\frac{n}{2n-1}>1/2.
\]
On that event a cross collision exists, so the value is at most $0.02$;
on the complement it is at most one. Therefore
$F\le1-0.98n/(2n-1)<0.51$ on every
colliding input. Its square satisfies
\[
 F^2\ge0.98^2>2/3\quad\text{on distinct inputs},\qquad
 F^2\le0.51^2<1/3\quad\text{on colliding inputs},
\]
and has degree at most $4K$. Since $0\le F\le1$ on every legal source
map, the same is true of $F^2$. Thus $F^2$ approximates element
distinctness on $[M]^{2n}$ with error below $1/3$ in the sense of
\cite[Definition 2.1]{ambainis}, is bounded on all inputs, and
$M=4(2n)^2$. The element-distinctness degree bound recalled above, applied with source length $N=2n$, gives
$4K=\Omega((2n)^{2/3})=\Omega(n^{2/3})$ for all sufficiently large $n$.
For the remaining bounded range of $n$, note that $\mathcal W_0$
consists of the constant functions, so the separation of $h(0)$ from
$h(D)$ forces $K\ge1$; decreasing $c_1$ covers these $n$.
\end{proof}

\begin{proposition}[Transfer to the general-input lower bound]\label{prop:degree-transfer}
Under Definition~\ref{def:transfer},
\[
 \bdeg(f)=\Omega(n^{5/3}),\qquad Q_{1/3}(f)=\Omega(n^{5/3}).
\]
The constants are uniform whenever the transfer constants are uniform.
\end{proposition}
\begin{proof}
Let $d=\bdeg(f)$ and let $p\in V_d$ attain it, so that $0\le p\le1$
on $\Omega$ and $|p-f|\le1/3$ on every required input. Fix once and
for all an odd integer $s_0$ with $e^{-s_0/18}\le0.01$, and consider
the majority polynomial
\[
 \operatorname{Maj}_{s_0}(t)
 =\sum_{j=(s_0+1)/2}^{s_0}\binom{s_0}{j}t^j(1-t)^{s_0-j}
 =\Pr\bigl[\operatorname{Bin}(s_0,t)\ge(s_0+1)/2\bigr],
\]
which lies in $[0,1]$ for $t\in[0,1]$. For $0\le t\le1/3$,
Hoeffding's inequality \cite{hoeffding} gives
$\operatorname{Maj}_{s_0}(t)\le\Pr[\operatorname{Bin}(s_0,t)-s_0t\ge s_0/6]
\le e^{-s_0/18}\le0.01$, and symmetrically
$\operatorname{Maj}_{s_0}(t)\ge0.99$ for $2/3\le t\le1$. Thus
$p'=\operatorname{Maj}_{s_0}(p)\in V_{s_0d}$ is globally in $[0,1]$
and approximates $f$ with error at most $0.01$ on required inputs.
If $s_0d>n^{5/3}$ the degree conclusion already holds. Otherwise use
the transfer with $L=s_0d$ and $a=1$. For large $n$, its error is at
most $1/200$. The support condition on $\mu_D$ gives
$(\mathcal Rp')(0)\ge0.99$ and
$(\mathcal Rp')(D)\le0.01$ for $D\ne0$.
Corollary~\ref{cor:normalize} therefore supplies $h$ satisfying
Lemma~\ref{lem:source}, with $K=\lfloor16s_0d/n\rfloor$.
Consequently $16s_0d/n\ge K\ge c_1n^{2/3}$, so
$d=\Omega(n^{5/3})$. Lemma~\ref{lem:polynomial} gives the query
lower bound.
\end{proof}

\section{Finite-field residual transfer}\label{sec:finite}

Fix a finite field $\F_q$. All constants in this section are absolute
and independent of $q$. We first work on the entire field-valued
residual space, then restrict to the Boolean cube to invoke
Section~\ref{sec:framework}.

\subsection{Characters and coordinate degree}

Choose a nontrivial additive character $\chi:\F_q\to\C$, for example
$\chi(a)=\exp(2\pi i\operatorname{Tr}_{\F_q/\F_\ell}(a)/\ell)$
when $q=\ell^s$ with $\ell$ prime (identifying the trace value with its
standard integer representative in the exponential). The trace map is
nonzero, hence the displayed character is nontrivial. For $u\ne0$,
multiplication by $u$ permutes $\F_q$; character orthogonality therefore
gives
$\E_{a\in\F_q}\chi(ua)=\one[u=0]$.
For matrices put
$\ip{S}{D}=\sum_{i,j}S_{ij}D_{ij}$ and let $\wt(S)$ count nonzero entries.
The characters on $\Omega_{n,q}$ are
\[
 (A,B,C)\longmapsto
 \chi\bigl(\ip{U}{A}+\ip{V}{B}+\ip{S}{C}\bigr).
\]
Write $V_L=V_L(\Omega_{n,q})$ for the coordinate filtration already
defined in Section~\ref{sec:framework}.

\begin{lemma}[Fourier description of coordinate degree]\label{ff:lem:degree}
$V_L$ consists precisely of the real-valued functions whose Fourier
coefficients vanish whenever $\wt(U)+\wt(V)+\wt(S)>L$.
\end{lemma}
\begin{proof}
The one-coordinate identities
\[
 \one[z_t=a]=q^{-1}\sum_{u\in\F_q}\chi(u(z_t-a)),\qquad
 \chi(uz_t)=\sum_{a\in\F_q}\chi(ua)\one[z_t=a]
\]
show equality of the complex character and assignment spans at every
support size. Taking real parts and applying Lemma~\ref{lem:degree}
gives the stated description.
\end{proof}

This degree is not finite-field algebraic degree. All polynomial lower
bounds in this manuscript concern real functions and one-hot coordinates.
No boundedness on invalid one-hot encodings is assumed or needed.

\subsection{Random systematic codes}\label{ff:sec:code}
Set $\delta=1/16$. Call $B$ row-good if
\begin{equation}\label{ff:eq:rowgood}
 \wt(v)+\wt(vB^\T)\ge\delta n
 \quad\text{for every nonzero row vector }v\in\F_q^n.
\end{equation}
Call $A$ column-good if
\begin{equation}\label{ff:eq:colgood}
 \wt(v)+\wt(A^\T v)\ge\delta n
 \quad\text{for every nonzero column vector }v\in\F_q^n.
\end{equation}
These are distance conditions on systematic linear codes of length $2n$.

\begin{lemma}\label{ff:lem:code}
Put $\mathcal H(t)=-t\log t-(1-t)\log(1-t)$ and
\[
 c_*=\frac{15}{16}\log2-2\mathcal H(1/32)>0,\qquad \eta_n^{\mathrm F}=e^{-c_*n}.
\]
A uniform $B$ fails \eqref{ff:eq:rowgood} with probability at most $\eta_n^{\mathrm F}$;
a uniform $A$ fails \eqref{ff:eq:colgood} with the same bound.
\end{lemma}
\begin{proof}
For fixed nonzero $v$, the vector $vB^\T$ is uniform in $\F_q^n$,
since its coordinates are independent nonzero linear functionals of
the independent uniform rows of $B$. For each fixed $v\ne0$ and each
$w$, the probability of $vB^\T=w$ is therefore $q^{-n}$.
Take a union bound over such pairs with $v\ne0$ and concatenated
weight at most $n/16$, and then enlarge their number by allowing
$v=0$. This gives
\begin{align}
 \Pr[B\text{ is not row-good}]
 &\le q^{-n}\sum_{j=0}^{\lfloor n/16\rfloor}
                     \binom{2n}{j}(q-1)^j \notag\\
 &\le\exp\left\{-n\left(\log q-2\mathcal H(1/32)
                                  -\frac{1}{16}\log(q-1)\right)\right\}.
 \label{ff:eq:codeprob}
\end{align}
There are $\binom{2n}{j}(q-1)^j$ concatenated pairs of weight $j$.
The first bound deliberately includes the non-failing boundary and the
pairs with $v=0$, so it remains an upper bound.
The second uses the binomial entropy bound
$\sum_{j\le tm'}\binom{m'}{j}\le e^{m'\mathcal H(t)}$ with $m'=2n$ and $t=1/32$,
and $(q-1)^j\le(q-1)^{n/16}$. Since $q\ge2$ and
$\log(q-1)\le\log q$,
$\log q-\frac1{16}\log(q-1)\ge\frac{15}{16}\log2$, so this is at most
$e^{-c_*n}$. Finally, $\mathcal H(t)\le t\log(1/t)+t$ gives
$c_*\ge(10\log2-1)/16>0$. The column case uses independent
columns of $A$; neither argument requires invertibility.
\end{proof}

\subsection{Transfer on field-valued residuals}
For any real function $p$ on $\Omega_{n,q}$, define
\begin{equation}\label{ff:eq:R}
 (\mathcal Rp)(D)=\E_{A,B}p(A,B,AB-D),
 \qquad D\in\F_q^{n\times n},
\end{equation}
where both factors are independent and uniform. For a residual frequency
$S$, write $r(S)$ and $c(S)$ for its numbers of nonzero rows and columns.
A function on residuals has \emph{row Fourier degree} at most $K$ if
every frequency $S$ in its Fourier support satisfies $r(S)\le K$, and
\emph{column Fourier degree} at most $K$ if every such $S$ satisfies
$c(S)\le K$. Let $\mathcal W_K^{(q)}$ be the real vector space of real
functions on residuals with both row and column Fourier degree at most
$K$.

\begin{theorem}[Uniform residual transfer]\label{ff:thm:transfer}
For each integer $L\ge0$, put
\[
 K=\lfloor16L/n\rfloor,\qquad
 M_{n,K}=\sum_{j=0}^{\min(K,n)}\binom nj2^j,\qquad
 \zeta_{n,L}=\eta_n^{\mathrm F}(1+2M_{n,K}).
\]
There is a real linear map $\mathcal H_L:V_L\to\mathcal W_K^{(q)}$ such that
\begin{equation}\label{ff:eq:transfer}
 \norm{\mathcal Rp-\mathcal H_Lp}_\infty
       \le\zeta_{n,L}\norm p_\infty\qquad(p\in V_L).
\end{equation}
Moreover, for every $a>0$ there is $n_1(a)$ such that
$\zeta_{n,L}\le e^{-c_*n/2}$ for all $n\ge n_1(a)$ and all integers
$0\le L\le a n^{5/3}$.
\end{theorem}

\begin{proof}
Fix $B$ and expand $p(A,B,\cdot\,)$ in the characters of $(A,C)$:
\begin{equation}\label{ff:eq:partial}
 \begin{aligned}
 p(A,B,C)&=\sum_{U,S}a_{U,S}(B)
                   \chi\bigl(\ip{U}{A}+\ip{S}{C}\bigr),\\
 a_{U,S}(B)&=0\qquad\text{if }\wt(U)+\wt(S)>L.
 \end{aligned}
\end{equation}
Here the coefficients are normalized with respect to uniform measure:
\[
 a_{U,S}(B)=\E_{A,C}\,p(A,B,C)\chi(-\ip{U}{A}-\ip{S}{C})
 =\sum_V\hat p(U,V,S)\chi(\ip{V}{B}),
\]
where $\hat p(U,V,S)$ denotes the Fourier coefficient of $p$ on
$\Omega_{n,q}$ at the frequency $(U,V,S)$. Since $p\in V_L$, every term of
the last sum with $\wt(U)+\wt(S)>L$ vanishes, which justifies the
vanishing condition in \eqref{ff:eq:partial}.
The matrix identity $\ip{S}{AB}=\ip{SB^\T}{A}$ and orthogonality in
the \emph{unconditioned} uniform variable $A$ give
\begin{equation}\label{ff:eq:fixedB}
 g_B(D):=\E_Ap(A,B,AB-D)
   =\sum_S a_{-SB^\T,S}(B)\chi(-\ip{S}{D}).
\end{equation}
By the vanishing condition in \eqref{ff:eq:partial}, a surviving residual
frequency (one with a nonzero coefficient in \eqref{ff:eq:fixedB}) satisfies
\begin{equation}\label{ff:eq:surviveR}
 \wt(S)+\wt(SB^\T)\le L.
\end{equation}
If $B$ is row-good, sum \eqref{ff:eq:rowgood} over the nonzero rows of
$S$. The resulting left side is exactly
$\wt(S)+\wt(SB^\T)$, so it is at least $\delta n r(S)$. Since $r(S)$
is integral, \eqref{ff:eq:surviveR} gives $r(S)\le\lfloor16L/n\rfloor=K$.
The subnormalized average
\[
 g_{\mathrm{row}}(D)=\E_B\bigl[\one[B\text{ row-good}]g_B(D)\bigr]
\]
has row Fourier degree at most $K$. With $g=\mathcal Rp$,
\begin{equation}\label{ff:eq:errors}
 \norm{g-g_{\mathrm{row}}}_\infty\le\eta_n^{\mathrm F}\norm p_\infty.
\end{equation}
Indeed, the omitted set of $B$ has probability at most $\eta_n^{\mathrm F}$, and
$|g_B(D)|\le\norm p_\infty$ uniformly in $B,D$.

Independently fix $A$ and write
\[
 p(A,B,C)=\sum_{V,S}b_{V,S}(A)
                    \chi(\ip{V}{B}+\ip{S}{C}),
 \qquad b_{V,S}(A)=0\text{ if }\wt(V)+\wt(S)>L,
\]
where the vanishing holds for the same reason as in \eqref{ff:eq:partial}.
Since $\ip{S}{AB}=\ip{A^\T S}{B}$, the corresponding average is
\begin{align*}
 g_{\mathrm{col}}(D)
 &=\E_A\left[\one[A\text{ column-good}]
          \E_B p(A,B,AB-D)\right]\\
 &=\E_A\left[\one[A\text{ column-good}]
          \sum_S b_{-A^\T S,S}(A)\chi(-\ip{S}{D})\right],
\end{align*}
where the inner $B$ average is uniform and unconditioned.
Every surviving frequency for a column-good $A$ satisfies
\[
 \wt(S)+\wt(A^\T S)\le L.
\]
Summing \eqref{ff:eq:colgood} over the nonzero columns of $S$ gives
$\wt(S)+\wt(A^\T S)\ge\delta n c(S)$ and hence $c(S)\le K$. Thus
$g_{\mathrm{col}}$ has column Fourier degree at most $K$ and
\begin{equation}\label{ff:eq:errorsC}
 \norm{g-g_{\mathrm{col}}}_\infty\le\eta_n^{\mathrm F}\norm p_\infty.
\end{equation}
These are two separate, subnormalized averages. In each calculation
the variable used for character orthogonality remains unconditioned;
we have not conditioned both factors to be good.

For each row $i$ of $D$, let $E_i$ be uniform averaging over that entire
row while holding the other entries fixed. These are commuting
projections of $L_\infty$ norm one. For $R\subseteq[n]$, define
\[
 Q_R=\prod_{i\in R}(I-E_i)\prod_{i\notin R}E_i,
 \qquad P_K=\sum_{|R|\le K}Q_R.
\]
On a character $\chi(\ip{S}{D})$, $E_i$ is the identity if row $i$ of
$S$ is zero and is zero otherwise. Hence $Q_R$ selects precisely row
support $R$, and $P_K$ selects row degree at most $K$. Also
\begin{equation}\label{ff:eq:projectionnorm}
 \norm{P_K}_{\infty\to\infty}
 \le\sum_{|R|\le K}2^{|R|}=M_{n,K}.
\end{equation}
This projection is not assumed to be an $L_\infty$ contraction; its full
$M_{n,K}$ cost is retained. No factor involving the row alphabet size
$q^n$ occurs. The projection is diagonal in the entrywise Fourier
basis and only deletes frequencies. It therefore cannot introduce a
frequency with more than $K$ nonzero columns. Consequently $\mathcal H_Lp:=P_Kg_{\mathrm{col}}$
has both required support restrictions. Since
$P_Kg_{\mathrm{row}}=g_{\mathrm{row}}$, the triangle inequality and
\eqref{ff:eq:errors}--\eqref{ff:eq:errorsC} give
\begin{align*}
 \norm{P_Kg_{\mathrm{col}}-g}_\infty
 &\le\norm{g_{\mathrm{row}}-g}_\infty+
              \norm{P_K(g_{\mathrm{col}}-g_{\mathrm{row}})}_\infty\\
 &\le\eta_n^{\mathrm F}\norm p_\infty+
              M_{n,K}(2\eta_n^{\mathrm F}\norm p_\infty),
\end{align*}
which proves \eqref{ff:eq:transfer}. The averages and row projections
preserve real functions, proving the asserted real linearity.

For $L\le a n^{5/3}$, $K\le16a n^{2/3}<n$ for all sufficiently large
$n$. If $K\ge1$, the crude estimate
$M_{n,K}\le(K+1)(2n)^K$ gives
$\log M_{n,K}=O_a(n^{2/3}\log n)=o(n)$; if $K=0$ the assertion is
immediate. Consequently $\log(1+2M_{n,K})\le c_*n/2$ for all
sufficiently large $n$, uniformly in this range of $L$. Multiplying by
$e^{-c_*n}$ proves the stated error bound.
\end{proof}

\subsection{Completing the finite-field lower bound}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Choose $A,B$ independently and uniformly over $\F_q^{n\times n}$,
and restrict residual averaging and the operator of
Theorem~\ref{ff:thm:transfer} to $\mathcal D_n$.
A field character with at most $K$ nonzero rows and columns depends
only on the corresponding rectangle of residual entries. Its
restriction to $\{0,1\}^{n\times n}$ therefore lies in the complex
span of the Boolean space $\mathcal W_K$. For a real-valued
combination, taking real parts gives membership in the real space.
No identification of the field character with a Boolean character
is required; in particular, no condition on $\chi(1)$ is used.

Restriction cannot increase the supremum norm. Hence the two restricted
operators satisfy Definition~\ref{def:transfer}, uniformly in $q$.
Every sampled triple has $AB-C=D$, so the required fiber condition
also holds. Proposition~\ref{prop:degree-transfer} proves the
coordinate-degree and query lower bounds. The matching upper bound
is the stored-submatrix walk of \cite{bs}; its ring-independent
query analysis is recalled in Section~\ref{sec:rings}.
\end{proof}

\section{Integer lattice masking and residual transfer}\label{sec:integer}

We now use ordinary integer arithmetic and specify the finite boxes
underlying Theorem~\ref{thm:integer}. For a positive integer $H$, set
\[
 I_H=[-2H,2H]\cap\Z,\qquad
 J_{n,H}=[-4nH^2-1,4nH^2+1]\cap\Z,
\]
\[
 \mathcal X_{n,H}
 =I_H^{n\times n}\times I_H^{n\times n}\times J_{n,H}^{n\times n},
 \qquad H_n=2^{100n},\qquad \mathcal X_n=\mathcal X_{n,H_n}.
\]
We prove the following quantitative form of Theorem~\ref{thm:integer}:
there are absolute $c>0$ and $n_0$ such that for every $n\ge n_0$
and integer $H\ge H_n$,
\[
 \bdeg(f|_{\mathcal X_{n,H}})\ge c n^{5/3},\qquad
 Q_{1/3}(f|_{\mathcal X_{n,H}})=\Theta(n^{5/3}),
\]
with constants independent of $H$. The choice $H=H_n$ gives the
$O(n)$-bit restriction in the headline theorem. The integer assertions
of Theorem~\ref{thm:strong} use this same family: they hold for every
$H\ge H_n$, with the factors sampled from $[-H,H]$ in its
distributional assertion.

Random factors are sampled from the inner box
$[-H,H]^{n\times n}\cap\Z^{n\times n}$.
This distinction is essential: the function norm and boundedness are
on the outer domain, which also contains the translated arguments.

Unlike finite-field character averaging, integer averaging is only
approximately invariant under a residual shift. We first construct
short integer lifts uniformly over all sparse observations, then
correct each row operator before tensoring. The arithmetic exceptional
set and the much smaller translation error are controlled separately.

\subsection{Effective surjectivity and short integer lifts}

For a rank-$d$ lattice $\Lambda$ in its Euclidean span, $\det\Lambda$
is its covolume and $\lambda_i(\Lambda)$ is the least radius of a
centered Euclidean ball containing $i$ linearly independent lattice vectors.
Let $B_2^d$ be the Euclidean unit ball.
We use Minkowski's second theorem in its standard form
\begin{equation}\label{iz:eq:minkowski}
 \prod_{i=1}^d\lambda_i(\Lambda)\le
 \frac{2^d}{\operatorname{vol}(B_2^d)}\det\Lambda
\end{equation}
for a rank-$d$ Euclidean lattice; see the general lattice statement
in~\cite[Section~2, equation~(12)]{ahl}.
An asymptotic version of the arithmetic step below also follows from the
rectangular-unimodular density theorem~\cite[Corollary~17]{mw}.
We instead give an elementary finite-box estimate, needed to control the
entry bit length.

\begin{lemma}[Effective surjectivity]\label{iz:lem:sieve}
Let $k,m,H$ be positive integers with $m>2k$ and
$H\ge\max\{k,4m\}$. Let $T$ be a $k\times m$ matrix with independent
uniform integer entries in $[-H,H]$. Put
$d=m-k$ and $W=2H+1$. Then
\begin{align}
 \Pr[T\Z^m\ne\Z^k]
 &\le3\,2^{-d}+\mathcal E_{k,m}(H),\label{iz:eq:sieve}\\
 \mathcal E_{k,m}(H)
 &=\frac{k}{W}
 +\frac{2^{m+1}(4m)^d}{dH^d}
 +2k\,2^dW^{-(m-2k+1)}.\notag
\end{align}
\end{lemma}
\begin{proof}
For a prime $p$, a rank-deficient matrix over $\mathbb F_p$ has all its
columns in one of at most $2p^{k-1}$ hyperplanes. For a fixed hyperplane,
condition on all but one coordinate with nonzero normal coefficient.
An interval of $W$ integers puts mass at most $p^{-1}+W^{-1}$ on a
specified residue. Thus
\begin{equation}\label{iz:eq:prime}
 \Pr[\rank(T\bmod p)<k]\le2p^{k-1}(p^{-1}+W^{-1})^m.
\end{equation}
If $p\le H/(2m)$, the right side is at most
$2e^{1/4}p^{-d-1}$. Since $d\ge2$,
\[
 \sum_{r=2}^{\infty}r^{-d-1}
 \le2^{-d}(1/2+1/d)\le2^{-d}.
\]
The union over these small primes costs less than $3\,2^{-d}$.

For $H/(2m)<p\le W$,~\eqref{iz:eq:prime} is at most
$2^{m+1}p^{-d-1}$. With $P_0=\lfloor H/(2m)\rfloor\ge H/(4m)$,
their total contribution is at most
\[
 2^{m+1}\sum_{r>P_0}r^{-d-1}
 \le\frac{2^{m+1}}{dP_0^d}
 \le\frac{2^{m+1}(4m)^d}{dH^d}.
\]

For $p>W$, first expose the square matrix $S_0$ formed by the first $k$
columns. A nonzero polynomial of total degree $k$ vanishes on at most
a $k/W$ fraction of a Cartesian grid with $W$ choices per coordinate
(the Schwartz--Zippel lemma \cite{schwartz}).
Applying this grid root bound to the determinant gives
$\Pr[\det S_0=0]\le k/W$. Condition on the exposed matrix $S_0$
with $\Delta_0=\det S_0\ne0$. By Hadamard's inequality and $H\ge k$,
\[
 |\Delta_0|\le(\sqrt k H)^k<W^{2k}.
\]
Thus fewer than $2k$ primes greater than $W$ divide $\Delta_0$. Any large prime
causing rank failure must be among this list, which depends only on $S_0$.

Fix such a prime and expose the remaining $d$ columns. While their span
together with $S_0$ is proper, the probability that a new column fails to
increase its rank is at most $1/W$: one nonzero linear equation allows
at most one of the $W<p$ possible pivot values. Define a failed step to
be false once full rank has been reached. This bound then holds
conditionally on every previous history. If final rank is still below
$k$, at least $d-k+1=m-2k+1$ steps failed. Repeated conditional
expectation and a union bound over their positions give probability at
most $2^dW^{-(m-2k+1)}$. Union over the fewer than $2k$ candidate primes
gives the final term of $\mathcal E_{k,m}(H)$.

Outside $\det S_0=0$, the image of $T$ has finite index in $\Z^k$.
It is a proper subgroup exactly when it fails to have full rank modulo
some prime, by Smith normal form. This proves~\eqref{iz:eq:sieve}.
\end{proof}

We will also use the elementary kernel-covolume identity: for every
surjective integer map $T:\Z^m\to\Z^k$,
\begin{equation}\label{iz:eq:covolume}
 \det(\ker T\cap\Z^m)=\sqrt{\det(TT^{\mathsf T})}.
\end{equation}
Indeed, choose an integer right inverse $U$ and an integer basis matrix
$Y$ of the kernel. The columns of $[Y\ U]$ form a basis of $\Z^m$.
In orthonormal coordinates splitting the real kernel and its orthogonal
complement, the two diagonal-block determinants have absolute values
$\det(\ker T\cap\Z^m)$ and $1/\sqrt{\det(TT^{\mathsf T})}$.
Their product is one.

\begin{lemma}[Euclidean primitive-vector estimate]\label{iz:lem:primitive}
Let $T$ and $W$ be as in Lemma~\ref{iz:lem:sieve}, and put $d=m-k$.
For a primitive nonzero $v\in\Z^m$, write $r_v=\norm v_2$. If $x$ is
uniform in $[-H,H]^m\cap\Z^m$, then
\begin{equation}\label{iz:eq:primitive}
 \Pr[x\cdot v=0]\le\frac{\sqrt2}{Wr_v}
       \exp\!\left(\frac{(m-1)^2r_v}{W}\right).
\end{equation}
Consequently, for every real $R\ge\sqrt m$,
\begin{align}\label{iz:eq:firstmoment}
 &\Pr[\exists\,0\ne v\in\ker T\cap\Z^m:\norm v_2\le R]\notag\\
 &\quad\le 2\,8^m\left(\frac{\sqrt2}{W}\right)^k
   \exp\!\left(\frac{k(m-1)^2R}{W}\right)
       \left(1+m^{-m/2}R^d\right).
\end{align}
\end{lemma}
\begin{proof}
The lattice $\Lambda_v=v^\perp\cap\Z^m$ has covolume $r_v$ by
\eqref{iz:eq:covolume}, since $v$ is primitive. Choose $j$ with $v_j\ne0$.
The $m-1$ independent kernel vectors $v_je_i-v_ie_j$, $i\ne j$, have
length at most $r_v$. Rounding coefficients in their parallelepiped
shows that the covering radius of $\Lambda_v$ is at most
$\mu=(m-1)r_v/2$; they need not generate the full lattice.

The Euclidean Voronoi cell of the full lattice has volume $r_v$ and
radius at most $\mu$. Its translates centered at lattice points in
$[-H,H]^m$ have disjoint interiors and lie in
$v^\perp\cap[-H-\mu,H+\mu]^m$. Ball's cube-slicing theorem
\cite{ball,mr} bounds that section's volume by
$\sqrt2(2H+(m-1)r_v)^{m-1}$. Dividing by $r_vW^m$ gives
\[
 \Pr[x\cdot v=0]\le\frac{\sqrt2}{Wr_v}
 \left(\frac{2H+(m-1)r_v}{W}\right)^{m-1}
 \le\frac{\sqrt2}{Wr_v}
 \left(1+\frac{(m-1)r_v}{W}\right)^{m-1}.
\]
Now $1+t\le e^t$ proves~\eqref{iz:eq:primitive}.

Let $N(t)$ count nonzero integer vectors of Euclidean norm at most $t$.
Disjoint unit cubes centered at such vectors fit in the ball of radius
$t+\sqrt m/2$. The standard bound
$\operatorname{vol}(B_2^m)\le(\sqrt{2\pi e}/\sqrt m)^m$ gives
\[
 N(t)\le8^m\quad(1\le t\le\sqrt m),\qquad
 N(t)\le8^m m^{-m/2}t^m\quad(t\ge\sqrt m).
\]
The two ranges use respectively $t+\sqrt m/2\le3\sqrt m/2$ and
$t+\sqrt m/2\le3t/2$, together with $(3/2)\sqrt{2\pi e}<8$.
Partial summation, including the possible atom at norm one, yields
\begin{align*}
 \sum_{0<\norm v_2\le R}\norm v_2^{-k}
 &=N(R)R^{-k}+k\int_1^R N(t)t^{-k-1}\,dt\\
 &\le8^m\left[1+(1+k/d)m^{-m/2}R^d\right]
 \le2\,8^m\left(1+m^{-m/2}R^d\right).
\end{align*}
Here $k\le d$. Every nonzero integer kernel vector has a primitive
divisor in the kernel. Raise~\eqref{iz:eq:primitive} to the $k$th power
for the independent rows, then sum over primitive vectors, overcounting
them by the displayed sum. This proves~\eqref{iz:eq:firstmoment}.
\end{proof}

\begin{lemma}[Quantitative short lifts]\label{iz:lem:lifts}
Let $n,k,m,H$ be integers satisfying $n\ge16$, $1\le k\le n/16$,
$15n/16\le m\le n$, and $H\ge2^{20n}$.
Let $T$ be a $k\times m$ matrix with independent uniform
integer entries in $[-H,H]$. Apart from an event of probability at most
\begin{equation}\label{iz:eq:geometric-error}
 2^{6n}H^{-3/7}+2n^2/H,
\end{equation}
the following implication holds: if $T\Z^m=\Z^k$, then every
$u\in\{-1,0,1\}^k$ has an integer lift with
\begin{equation}\label{iz:eq:shortlift}
 Tw=u,\qquad \norm w_1\le 2^n n^{3/2}\sqrt H.
\end{equation}
\end{lemma}
\begin{proof}
Put $W=2H+1$, $d=m-k\ge14k$, and
\[
 \beta=\frac{k-1/2}{d-1},\qquad
 b=m^{m/(2(d-1))},\qquad R=\lfloor bH^\beta\rfloor.
\]
The identity $k-\beta d=(d/2-k)/(d-1)$ and the bound $d\ge14k$, together with the
other hypotheses, give
\[
 \frac1{2(n-2)}\le\beta<\frac1{14},\quad
 k-\beta d>\frac37,\quad
 \sqrt m\le b\le m,\quad R\ge bH^\beta/2\ge\sqrt m.
\]
For the last inequalities, $H^\beta\ge2^{10}$ and
$\lfloor x\rfloor\ge x/2$ for $x\ge2$ justify the floor in $R$.
Since $R\le bH^\beta\le nH^{1/14}$ and $n^4\le2^n$ for $n\ge16$, we
also have
\[
 \frac{k(m-1)^2R}{W}\le\frac{n^4}{2H^{13/14}}\le1.
\]
Since $m^{-m/2}b^d=b\le n$,~\eqref{iz:eq:firstmoment} bounds the
short-vector probability by
\[
 2e\,8^n2^{n/2}(1+n)H^{-3/7}\le2^{6n}H^{-3/7}.
\]

On integer surjectivity, $\Lambda=\ker T\cap\Z^m$ is a rank-$d$
lattice. Equation~\eqref{iz:eq:covolume} and Hadamard's inequality give
$\det\Lambda\le m^{k/2}H^k$.

Outside the short-vector event, the first successive minimum exceeds
$R$. Minkowski's theorem~\eqref{iz:eq:minkowski} and
$\operatorname{vol}(B_2^d)\ge(2/\sqrt d)^d$ yield
\[
 \lambda_d(\Lambda)\le
 \frac{d^{d/2}m^{k/2}H^k}{R^{d-1}}
 \le2^{d-1}(d/m)^{d/2}\sqrt H\le2^n\sqrt H.
\]
The middle inequality uses $R\ge bH^\beta/2$ and the exact
cancellation $b^{d-1}=m^{m/2}$.

For rows $t_i$ of $T$, put
$r_i=\operatorname{dist}(t_i,\operatorname{span}\{t_j:j\ne i\})$.
Condition on the other rows and choose a unit normal $v$ to their span.
Some $|v_j|\ge1/\sqrt m$. The event $r_i<\sqrt k$ forces
$|v\cdot t_i|<\sqrt k$, which, after fixing the other entries of $t_i$,
allows at most $2\sqrt{km}+1$ integer pivot values. Consequently
\[
 \Pr[\text{some }r_i<\sqrt k]
 \le\frac{k(2\sqrt{km}+1)}{W}\le\frac{2n^2}{H}.
\]
On the complementary event the rows are independent, and the
Schur-complement identity
\[
 \operatorname{tr}((TT^{\mathsf T})^{-1})=\sum_i r_i^{-2}\le1
\]
implies $\sigma_{\min}(T)\ge1$.

For $\norm u_2\le\sqrt k$, the minimum-norm real solution has norm at
most $\sqrt k$. Subtracting a lattice vector from any integer solution
puts it within $d\lambda_d/2$ of that real solution: choose $d$
independent kernel vectors of lengths at most $\lambda_d$ and round
coefficients in their parallelepiped. A basis of the full lattice is
not required. Thus
\[
 \norm w_1\le\sqrt m(\sqrt k+d\lambda_d/2)
 \le n+2^{n-1}n^{3/2}\sqrt H\le2^n n^{3/2}\sqrt H.
\]
Combining the exceptional events proves the lemma.
\end{proof}

For a fixed $w\in\Z^m$ and $a$ uniform on $[-H,H]^m\cap\Z^m$,
\begin{equation}\label{iz:eq:TV}
 \TV(a,a+w)=1-\prod_j\left(1-\frac{|w_j|}{2H+1}\right)_+
 \le\frac{\norm w_1}{2H+1}.
\end{equation}
Here $\TV$ is total-variation distance between probability laws,
$\TV(\mu,\nu)=\tfrac12\sum_x|\mu(x)-\nu(x)|$, and
$(t)_+=\max\{t,0\}$. The product counts the fraction of box points
in the overlap of the two translates; the inequality follows from
$1-\prod_j(1-a_j)\le\sum_j a_j$ for $a_j\in[0,1]$ when
all $|w_j|\le2H+1$. If a displacement exceeds $2H+1$, the right
side of~\eqref{iz:eq:TV} is already at least one.
Thus the lifts hide bounded shifts at equal factor widths.

\subsection{Uniformity over sparse observations}

Put $\delta=1/16$ and let $\mathcal H$ be the entropy function of
Lemma~\ref{ff:lem:code}, so that
\[
 c_*=(1-\delta)\log2-2\mathcal H(\delta/2)
 =\frac{15}{16}\log2-2\mathcal H(1/32)
\]
is the constant of that lemma; numerically $c_*>0.3717$. Define
\[
 \eta_n^{\mathrm Z}=3e^{-c_*n},\qquad H_n=2^{100n}.
\]
A random factor $B$ has independent uniform entries in $[-H,H]\cap\Z$.

\begin{lemma}[Explicit good factors]\label{iz:lem:good}
For every $n\ge16$ and integer $H\ge H_n$, outside a set of $B$ of
probability at most $\eta_n^{\mathrm Z}+2^{-33n}$, every map
\[
 T_{I,J}=B[I^c,J]^{\mathsf T}:\Z^{n-u}\longrightarrow\Z^v,\qquad
 u=|I|,\quad v=|J|\ge1,\quad u+v\le\delta n,
\]
is onto and every $z\in\{-1,0,1\}^v$ has a preimage with
$\ell_1$ norm at most $\rho_nH$, where $\rho_n=2^{-48n}$.
Here $I^c=[n]\setminus I$. The corresponding statement holds for an
independent factor $A$ with the same entry law and maps $A[J,I^c]$, with the
same probability bound.
\end{lemma}
\begin{proof}
Each pattern meets the hypotheses of Lemmas~\ref{iz:lem:sieve}
and~\ref{iz:lem:lifts}, with $k=v$, $m=n-u$, and
$d_0=n-u-v\ge15n/16$. Indeed $1\le k=v\le\delta n=n/16$ and
$m=n-u\ge n-\delta n+v\ge15n/16$, so $m>2k$; moreover
$H\ge H_n=2^{100n}\ge\max\{k,4m,2^{20n}\}$ and $n\ge16$. The leading arithmetic terms sum to at most
\[
 3\,2^{-n}\sum_{r\le\delta n}\binom{2n}{r}2^r
 \le3\exp\{-n[(1-\delta)\log2-2\mathcal H(\delta/2)]\}=\eta_n^{\mathrm Z}.
\]
There are at most $4^n$ patterns. Their geometric remainders sum to
\[
 2^{8n}H^{-3/7}+2^{2n+1}n^2/H\le2^{-34n}.
\]
Indeed their binary logarithms are at most $-(244/7)n$ and $-97n$.
For the three arithmetic remainders in~\eqref{iz:eq:sieve}, including
the factor $4^n$, binary logarithms are bounded respectively by
\[
 -97n,\qquad
 3n+1-\tfrac{2985}{32}n^2,\qquad
 3n+1+\log_2n-100n(7n/8+1).
\]
Here $\log_2(4n)\le n/2$, $d_0\ge15n/16$, and
$m-2k+1=n-u-2v+1\ge7n/8+1$. The first arithmetic error term is at most
$2^{-97n}$ and the other two are each at most $2^{-98n}$. Their sum is
therefore at most $2^{-96n}$; together with
the geometric error this is below $2^{-33n}$.
Finally,
\[
 \frac{2^n n^{3/2}}{\sqrt H}\le
 2^{-49n}n^{3/2}\le2^{-48n},
\]
so Lemma~\ref{iz:lem:lifts} supplies every required lift. All bounds
decrease with $H$.
\end{proof}

\subsection{Row-local correction and residual transfer}

Residuals in this section belong to the finite Boolean cube
$\mathcal D_n=\{0,1\}^{n\times n}$. This is a set of integer residuals;
it does not change multiplication to Boolean or mod-two multiplication.
Use the Boolean characters and space $\mathcal W_K$ of
Section~\ref{sec:framework}, and put $V_L=V_L(\mathcal X_{n,H})$.
A function has row Fourier degree at most $K$ if every character
in its Fourier expansion meets at most $K$ rows; column Fourier
degree is analogous. Thus $\mathcal W_K$ is the intersection of
these subspaces. Operator norms in this subsection are induced by
the supremum norms on the full finite domains. Define
\[
 (\mathcal R_Hp)(D)=\E_{A,B}p(A,B,AB-D),
\]
where $A,B$ are independent inner-box factors of width $H$.

\begin{theorem}[Uniform integer transfer]\label{iz:thm:transfer}
For every fixed $a>0$, there is an $n_0(a)$ such that, for every
$n\ge n_0(a)$ and integer $H\ge H_n$, simultaneously for
integers $0\le L\le an^{5/3}$ there is a real linear map
$\mathcal H_{H,L}:V_L\to\mathcal W_K$, $K=\lfloor16L/n\rfloor$,
satisfying
\begin{equation}\label{iz:eq:transfer}
 \norm{\mathcal R_Hp-\mathcal H_{H,L}p}_\infty
       \le e^{-c_*n/2}\norm p_\infty.
\end{equation}
The box threshold $H_n=2^{100n}$ is independent of $p$, $L$, and $a$.
\end{theorem}
\begin{proof}
We first construct a corrected averaging operator for one row. All
spaces below are finite and carry the supremum norm. Write
\[
 \mathcal Z=I_H^n\times J_{n,H}^n,\qquad
 \mathcal D=\{0,1\}^n,
\]
and, for a fixed inner-box factor $B$, define
\[
 (T_BF)(d)=\E_{x\in[-H,H]^n\cap\Z^n}F(x,xB-d),\qquad
 (S_BF)(d)=(T_BF)(0),
\]
where $x$ is a row vector and $xB$ is its product with $B$.
Both operators map functions on $\mathcal Z$ to functions on
$\mathcal D$ and have norm one; $S_B$ has constant output.

Suppose $B$ is good in Lemma~\ref{iz:lem:good}. If $F$ depends only
on the coordinates $I$ of its first argument and the coordinates $J$
of its second argument, with $|I|+|J|<n/16$, then
\begin{equation}\label{iz:eq:local-mask}
 \norm{(T_B-S_B)F}_\infty\le\rho_n\norm F_\infty.
\end{equation}
Indeed, for each $d$, choose an integer $w$ zero on $I$ such that
$wB[:,J]=-d_J$ and $\norm w_1\le\rho_nH$. If $J$ is empty, take
$w=0$. The observed arguments of $F$ at $(x,xB-d)$ and
$(x+w,(x+w)B)$ agree. Since $\rho_n\le1$, we have
$|x_j+w_j|\le2H$ and $|((x+w)B)_j|\le2nH^2$; also
$|(xB-d)_j|\le nH^2+1$. Hence both arguments lie in $\mathcal Z$, and
\eqref{iz:eq:TV} gives $\TV(x,x+w)\le\rho_n/2$. Apply the elementary
inequality $|\E_\mu G-\E_\nu G|\le2\TV(\mu,\nu)\norm G_\infty$, valid
for bounded $G$ and probability measures $\mu,\nu$, to
$G(y)=F(y,yB)$ with $\mu,\nu$ the laws of $x$ and $x+w$; on the union
of their supports $|G|\le\norm F_\infty$. This
proves~\eqref{iz:eq:local-mask}. The translation $w$ does not
depend on $x$ or on the values of $F$.

Put $r=\lceil n/16\rceil$. For each of the $2n$ coordinates of
$\mathcal Z$, let $Z_t$ set that coordinate to zero. Define the
anchored local projection
\[
 \Pi_S=\prod_{t\in S}(I-Z_t)\prod_{t\notin S}Z_t,\qquad
 \Pi=\sum_{|S|<r}\Pi_S,\qquad
 d_n=\sum_{s=0}^{r-1}\binom{2n}{s}2^s\le3^{2n}.
\]
These operators act on all functions on $\mathcal Z$, not merely
on a low-degree subspace. The operators $Z_t$ commute and have norm one. Their products satisfy
$\sum_S\Pi_S=I$. If $F$ depends on a coordinate set $U$, then
$\Pi_SF=0$ whenever $S\not\subseteq U$. Thus $\Pi_SF$ depends
only on $S$ and has norm at most $2^{|S|}\norm F_\infty$; $\Pi$ is
the identity on functions of coordinate degree less than $r$ on
$\mathcal Z$.
Since $|S|<r$ implies $|S|<n/16$,~\eqref{iz:eq:local-mask} gives
\[
 \norm{(T_B-S_B)\Pi}\le\rho_nd_n=:\epsilon_n.
\]
Define the signed, not necessarily positive, operator
\[
 \widetilde T_B=T_B-(T_B-S_B)\Pi.
\]
Then
\begin{equation}\label{iz:eq:corrected-row}
 \norm{\widetilde T_B-T_B}\le\epsilon_n,\qquad
 \norm{\widetilde T_B}\le1+\epsilon_n,
 \qquad \widetilde T_BF=S_BF\quad(F\in V_{r-1}(\mathcal Z)).
\end{equation}

For fixed $B$, regard $p_B=p(A,B,C)$ as a function on $\mathcal Z^n$.
It has norm at most $\norm p_\infty$ and coordinate degree at most
$L$. Conditional residual averaging is exactly $T_B^{\otimes n}p_B$.
The corrected image $\widetilde T_B^{\otimes n}p_B$ has row Fourier
degree at most $\lfloor L/r\rfloor\le K$. To verify this, expand
algebraically in assignment indicators on at most $L$ coordinates.
Such an indicator factors across rows. If it specifies $s_i<r$
coordinates in row $i$,~\eqref{iz:eq:corrected-row} makes that output
row constant. Since $\sum_i s_i\le L$, at most $\lfloor L/r\rfloor$
rows remain. This expansion identifies the output subspace only;
no bound on the expansion's coefficients is used.

Supremum operator norms on finite spaces are maximum absolute row sums
and therefore multiply under tensor products, even for signed operators.
Telescoping~\eqref{iz:eq:corrected-row} therefore gives
\begin{equation}\label{iz:eq:tensor-error}
 \norm{\widetilde T_B^{\otimes n}-T_B^{\otimes n}}
 \le\epsilon_n\sum_{j=0}^{n-1}(1+\epsilon_n)^j
 =(1+\epsilon_n)^n-1.
\end{equation}
Set
\[
 q_{\mathrm{row}}(D)=\E_B\one[B\text{ good}]
           (\widetilde T_B^{\otimes n}p_B)(D).
\]
The integrand is defined to be zero for bad $B$. This average is linear
in $p$ and has row Fourier degree at most $K$.
With $g=\mathcal R_Hp$, discarding bad $B$ on the original norm-one
averaging operator costs only their probability. Hence
\begin{equation}\label{iz:eq:one-sided}
 \norm{g-q_{\mathrm{row}}}_\infty\le
 \bigl(\eta_n^{\mathrm Z}+2^{-33n}+(1+\epsilon_n)^n-1\bigr)\norm p_\infty.
\end{equation}
Here $\epsilon_n\le3^{2n}2^{-48n}\le2^{-44n}$. For $n\ge16$,
\[
 (1+\epsilon_n)^n-1\le e^{n\epsilon_n}-1
 \le2n\epsilon_n\le2^{-43n}.
\]
Since $c_*<\log2$, the coefficient in~\eqref{iz:eq:one-sided} is at
most $2\eta_n^{\mathrm Z}$. Apply the same construction separately to
$(B^{\mathsf T},A^{\mathsf T},C^{\mathsf T})$, fixing good $A$.
This gives $q_{\mathrm{col}}$ of column Fourier degree at most $K$ with the same
bound. Neither construction conditions both factors to be good.

Define the row projection $P_K$ on functions of Boolean residuals as
in the proof of Theorem~\ref{ff:thm:transfer}, with $E_i$ now the
uniform average over row $i$ of $D\in\{0,1\}^{n\times n}$: on a Boolean
character $\chi_S$, $E_i$ is the identity if row $i$ of $S$ is empty
and zero otherwise, so
$P_K=\sum_{|R|\le K}\prod_{i\in R}(I-E_i)\prod_{i\notin R}E_i$
retains exactly the characters meeting at most $K$ rows. It has norm
at most $M_{n,K}$ by the same count, fixes $q_{\mathrm{row}}$, and
preserves column degree because it only deletes characters. Thus
$\mathcal H_{H,L}p=P_Kq_{\mathrm{col}}\in\mathcal W_K$, and the
same triangle estimate, using both one-sided errors
$2\eta_n^{\mathrm Z}\norm p_\infty$, gives
\begin{equation}\label{iz:eq:assembled}
 \norm{g-\mathcal H_{H,L}p}_\infty
 \le2\eta_n^{\mathrm Z}(1+2M_{n,K})\norm p_\infty.
\end{equation}
As there, $\log M_{n,K}=O_a(n^{2/3}\log n)=o(n)$ uniformly for
$L\le an^{5/3}$, including $K=0$. Since
$\eta_n^{\mathrm Z}=3e^{-c_*n}$, this proves
\eqref{iz:eq:transfer} after increasing $n_0(a)$, which we also take
to be at least $16$ so that Lemma~\ref{iz:lem:good} applies.
All operations defining $\mathcal H_{H,L}$ are real linear.
\end{proof}

\subsection{Completing the integer lower bound}

\begin{proof}[Proof of Theorem~\ref{thm:integer} and its quantitative form]
For each Boolean residual $D$, let $\mu_D$ be the law of
$(A,B,AB-D)$ with independent inner-box factors. These triples
belong to $\mathcal X_{n,H}$ and satisfy $f=\one[D=0]$.
Theorem~\ref{iz:thm:transfer} verifies
Definition~\ref{def:transfer}, uniformly over $H\ge H_n$.
Proposition~\ref{prop:degree-transfer} supplies the degree and
query lower bounds; the stored-submatrix verifier supplies the
matching upper bound. At $H=H_n$, every entry in the outer domain
has magnitude at most $4n\,2^{200n}+1$, hence has $O(n)$ bits.
The oracle returns that complete exact value, so this statement is
not a bit-query lower bound.
\end{proof}

\section{Optimal query complexity over unital rings}\label{sec:rings}

We combine the arithmetic branches by transferring finite restrictions
to $R$, which may be infinite, noncommutative, or have zero divisors.
This completes the query-complexity assertion of Theorem~\ref{thm:main}
using only the polynomial lower bounds of the preceding sections.
The adversary assertion is deferred to Section~\ref{sec:ring-strong}.

\begin{proof}[Proof of Theorem~\ref{thm:main}: query complexity]
\emph{Characteristic-zero lower bound.}
If $\operatorname{char}R=0$, the map $\iota:\Z\to R$ given by
$\iota(a)=a1_R$ is an injective ring homomorphism with central image.
Apply it to every entry of an integer instance. Then
\[
 \iota(A)\iota(B)-\iota(C)=\iota(AB-C),
\]
so verification is preserved exactly. In particular, the finite hard
restriction from the lower-bound assertion of Theorem~\ref{thm:integer}
embeds in $R$ without changing its matrix dimension.

\emph{Positive-characteristic lower bound.}
Let $\operatorname{char}R=m\ge2$, choose a prime $p\mid m$, and set
\[
 e=(m/p)1_R.
\]
The additive order of $1_R$ is $m$, so $e$ has additive order exactly $p$.
For matrices $A,B,C$ over $\mathbb F_p$, let
$\widehat A,\widehat B,\widehat C$ be their entrywise integer
representatives in $\{0,\ldots,p-1\}$. Define
\begin{equation}\label{iz:eq:ring-encoding}
 A'_{ij}=\widehat A_{ij}1_R,\qquad
 B'_{ij}=\widehat B_{ij}e,\qquad
 C'_{ij}=\widehat C_{ij}e.
\end{equation}
Distributivity and multiplication by integer multiples of the identity give
\begin{equation}\label{iz:eq:ring-residual}
 (A'B'-C')_{ij}
 =\left(\sum_k\widehat A_{ik}\widehat B_{kj}
              -\widehat C_{ij}\right)e.
\end{equation}
Since an integer multiple $te$ vanishes exactly when $p\mid t$,
$A'B'=C'$ in $R$ if and only if $AB=C$ in $\mathbb F_p$.
We therefore apply the finite-prime-field query lower bound of
Theorem~\ref{thm:finite}. No embedded field in $R$ is required.
The encoding is intentionally asymmetric: $e$ need not be
idempotent, so multiplying both factors by $e$ would not give
\eqref{iz:eq:ring-residual}.

\emph{Oracle preservation.}
Each transformed entry depends on one source entry through a fixed map.
One can simulate its value oracle by querying that entry into an ancilla,
computing the encoded answer reversibly, and uncomputing the ancilla,
using a constant number of source queries.

\emph{Upper bound.}
Use the stored-submatrix variant \emph{Verify Full} of
Buhrman and \v Spalek~\cite[Sections~4.1 and~6.1]{bs}. More generally,
consider $A\in R^{t\times k}$, $B\in R^{k\times t}$, and
$C\in R^{t\times t}$ with $1\le t\le2k$.
For $t\ge8$, choose independent uniform $r$-subsets
$U,V\subseteq[t]$, where $1\le r\le t/2$, and cache
\[
 A[U,:],\qquad B[:,V],\qquad C[U,V].
\]
Preparing the subset superposition and these data costs
$S=O(kr+r^2)=O(kr)$ queries, using $r\le t/2\le k$. The walk is the
lazy product chain on $\binom{[t]}{r}\times\binom{[t]}{r}$: with
probability $1/2$ stay put, otherwise choose one of the two
coordinates uniformly and move it by one Johnson step. Each move
replaces one selected row or column; updating the cache and
uncomputing removed entries costs $U_{\rm qry}=O(k+r)=O(k)$ queries.
The Johnson graph $J(t,r)$ has normalized spectral gap $t/(r(t-r))$
and all its normalized eigenvalues are at least $-1/(t-r)$, so for
$r\le t/2$ the lazy product chain is reversible and ergodic with
eigenvalue gap $\delta=\Theta(1/r)$ in the sense of \cite{mnrs}.
A state is marked when $A[U,:]B[:,V]\ne C[U,V]$.
This exact check uses only cached values and ordered sums, with no
division or random scalar compression; the integral-domain hypothesis
is therefore unnecessary, and the conditional phase flip is computed
reversibly from the cache without queries. If $AB\ne C$, a fixed
wrong entry is captured with probability $\varepsilon\ge(r/t)^2$;
if $AB=C$, no state is marked. The quantum-walk
bound~\cite[Theorem~3]{mnrs}, with checking cost zero,
gives bounded-error query cost
\begin{equation}\label{eq:walk-query-cost}
 O\!\left(S+\frac{U_{\rm qry}}{\sqrt{\delta\varepsilon}}\right)
 =O\!\left(kr+\frac{kt}{\sqrt r}\right).
\end{equation}
Taking $r=\lfloor t^{2/3}\rfloor$, which satisfies $1\le r\le t/2$ for
$t\ge8$, gives $O(kt^{2/3})$ queries.
For $t<8$, reading all $2kt+t^2$ entries costs $O(k)$ and suffices.
Setting $t=k=n$ proves the $O(n^{5/3})$ upper bound.
This is a query bound only: the exact cached checks may use
substantially more arithmetic time and workspace.
\end{proof}

In particular, Theorem~\ref{thm:main} applies to every finite or
infinite field, with no averaging over an infinite field required.

\paragraph{Why the hypotheses matter.}
Without an identity, the universal exponent can fail: give a nontrivial
abelian group the multiplication $xy=0$. Then verification reduces to
testing $C=0$ and has query complexity $\Theta(n)$, by quantum search
over its $n^2$ entries and the matching lower bound on a two-element
entry restriction~\cite{beals}. The zero ring has only YES inputs and
needs no queries. Thus both hypotheses in Theorem~\ref{thm:main} matter.

\section{Shared distributional and adversary lower bounds}\label{sec:strong}

With the universal-ring query bound established, we prove
Theorem~\ref{thm:strong} for both arithmetic settings at once, and then
complete the adversary assertion of Theorem~\ref{thm:main} in
Section~\ref{sec:ring-strong}.
Let $\Omega$ be either $\Omega_{n,q}$ or $\mathcal X_{n,H}$,
and $f=\one[AB=C]$ on that finite product domain.
Use the corresponding Boolean residual averaging map and transfer
operator established in Sections~\ref{sec:finite} and~\ref{sec:integer}.
The common arithmetic argument uses only Definition~\ref{def:transfer}
and the corresponding averaging distributions.
In particular, its constants are uniform in $q$ and in $H\ge H_n$,
respectively.

\subsection{A quantitative collision test}\label{sec:collision}
\begin{lemma}[A quantitative collision test]\label{lem:collisiontest}
Suppose $h\in\mathcal W_K$, $0\le h\le1$, and
\[
 \alpha=h(0),\qquad \beta=\frac{1}{n^2}\sum_{i,j}h(E_{ij}),
 \qquad\alpha-\beta\ge1/32.
\]
Then $K\ge c_0 n^{2/3}$ for all sufficiently large $n$, where $c_0>0$
is an absolute constant.
\end{lemma}
\begin{proof}
Set $N=32n^2$ and $M=48n^2$. Given a source map $u:[N]\to[M]$,
choose $2n$ distinct domain positions uniformly in order, put the first
$n$ into a list $I$ and the last $n$ into a list $J$, and set
\[
 \Psi(u)=\E_{I,J}h\bigl(D(u|_I,u|_J)\bigr).
\]
For each choice the polynomial degree is at most $2K$ by
Lemma~\ref{lem:pullback}: each sampled label is replaced by the value
of $u$ at its fixed sampled position. This substitution sends each
one-hot label indicator to a single one-hot source indicator. The
sampling law is independent of $u$, so its average has the same degree
bound. Equal \emph{values} at different positions do not identify the
source coordinates. Also
$0\le\Psi\le1$ for every source map, whether or not it satisfies the
collision promise. If $u$ is injective, $\Psi(u)=\alpha$.

Now fix any exactly two-to-one map $u$. Its equal-value pairs form a
perfect matching on the $N$ domain positions. Let $Z$ count matched
pairs with one endpoint in each sampled list. Equivalently, $Z$ is the
number of nonzero entries of $D(u|_I,u|_J)$. Writing $Z$ as the sum
of its $n^2$ cross-pair indicators gives
\begin{equation}\label{eq:moments}
 \mu:=\E Z=\frac{n^2}{N-1},\qquad
 \mu_2:=\E Z(Z-1)=\frac{n^2(n-1)^2}{(N-1)(N-3)}.
\end{equation}
For the first identity, each of the $n^2$ cross pairs is a matching edge
with probability $1/(N-1)$. For the second, two matching edges cannot
share an endpoint. There are $n^2(n-1)^2$ ordered pairs of disjoint
cross edges, and the probability that both belong to a uniform perfect
matching is $1/((N-1)(N-3))$. Thus
\begin{equation}\label{eq:mubounds}
 \mu\ge1/32,\qquad
 \frac{\mu_2}{\mu}=\frac{(n-1)^2}{32n^2-3}\le1/32.
\end{equation}
Put $P_1=\Pr[Z=1]$ and $P_{\ge2}=\Pr[Z\ge2]$. Since
$z\le z(z-1)$ for integers $z\ge2$,
\[
 P_1\ge\mu-\mu_2,\qquad P_{\ge2}\le\mu_2/2.
\]
On $Z=0$ the residual is zero. Conditional on $Z=1$, the sole nonzero
position is uniform in $[n]^2$: independent permutations of the two
list orders act transitively on these positions and preserve the
sampling law and the event. Hence the conditional average of $h$ is
$\beta$. On $Z\ge2$ it is some $w\in[0,1]$ (take any such $w$ if
this event is null). It follows that
\begin{align}
 \alpha-\Psi(u)
 &=P_1(\alpha-\beta)+P_{\ge2}(\alpha-w)\notag\\
 &\ge(\mu-\mu_2)(\alpha-\beta)-\mu_2/2\notag\\
 &\ge\mu\left(\frac{31}{32}\,\frac{1}{32}-\frac{1}{64}\right)
 \ge \frac{15}{32768}=:\gamma.\label{eq:collisiongap}
\end{align}

To amplify, put $\theta=\alpha-\gamma/2$ and fix
$r=\lceil2\gamma^{-2}\log6\rceil$. The polynomial
\[
 A_\alpha(t)=\Pr[\operatorname{Bin}(r,t)/r\ge\theta]
\]
is the sum of the binomial terms with
$j\ge\lceil r\theta\rceil$. The hypothesis gives $\alpha\ge1/32$,
while $\gamma<1/32$, so $0<\theta<1$. Hence $A_\alpha$ has degree at
most $r$ and lies in $[0,1]$ throughout $[0,1]$.
Hoeffding's inequality \cite{hoeffding} gives
$A_\alpha(\alpha)\ge5/6$ and $A_\alpha(t)\le1/6$ for
$0\le t\le\alpha-\gamma$, since both tail events are at distance
at least $\gamma/2$ from the mean. Thus $A_\alpha(\Psi)$ is a collision
approximant of degree at most $2rK$, globally bounded on all source maps.
The imported lower bound yields $2rK\ge c_{\rm col}N^{1/3}$.
Taking $c_0=c_{\rm col}32^{1/3}/(2r)$ proves the lemma;
$r$ is an absolute constant independent of $\alpha$ and $h$.
\end{proof}

\subsection{The uniform seed and average-case hardness}\label{sec:seed}

Let $\mathcal A$ be $\F_q^{n\times n}$ in the finite-field case and
$([-H,H]\cap\Z)^{n\times n}$ in the integer case. Let $P_\Yes$ be the law of $(A,B,AB)$ for
independent uniform $A,B\in\mathcal A$, and let $P_\No$ be the law
of $(A,B,AB-E_{ij})$ with $(i,j)$ independently uniform. Define
\begin{equation}\label{eq:seed}
 \lambda_0=\frac12(P_\Yes-P_\No).
\end{equation}
For a signed measure $\rho$ on $\Omega$, write
$\norm\rho_1=\sum_{z\in\Omega}|\rho(z)|$ and
$\rho(p)=\sum_z\rho(z)p(z)$. Explicitly,
\begin{equation}\label{eq:seedweights}
 \lambda_0(A,B,C)=
 \begin{cases}
 (2|\mathcal A|^2)^{-1},&
 (A,B)\in\mathcal A^2,\ C=AB,\\
 -(2n^2|\mathcal A|^2)^{-1},&
 (A,B)\in\mathcal A^2,\ AB-C=E_{ij}\text{ for some }i,j,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The two supports are disjoint, so
$\norm{\lambda_0}_1=1$, $\lambda_0(1)=0$, and $\lambda_0(f)=1/2$.
Although the integer seed is supported on inner-box factors, all
function norms and all LP variables below use the full outer domain
$\mathcal X_{n,H}$.

\begin{theorem}[Restricted norm bound]\label{thm:seed}
There are $a>0$ and $n_0$ such that, for all $n\ge n_0$ and integers
$0\le L\le a n^{5/3}$,
\begin{equation}\label{eq:seednorm}
 \sup\{ |\lambda_0(p)|:p\in V_L,\ \norm p_\infty\le1\}\le1/16.
\end{equation}
\end{theorem}
\begin{proof}
Choose $a=\min\{1,c_0/32\}$, where $c_0$ is from Lemma~\ref{lem:collisiontest}.
Suppose \eqref{eq:seednorm} fails. Replace $p$ by $-p$ if necessary,
so that $\lambda_0(p)>1/16$, and put $p_+=(1+p)/2$. Then
$0\le p_+\le1$ on all triples. Its residual average $g=\mathcal Rp_+$
satisfies the exact identity
\[
 g(0)-\frac{1}{n^2}\sum_{i,j}g(E_{ij})=\lambda_0(p)>1/16.
\]
Indeed, the left side is
$\E_{P_\Yes}p_+-\E_{P_\No}p_+
=(\E_{P_\Yes}p-\E_{P_\No}p)/2$.
Apply Corollary~\ref{cor:normalize}, with
$K=\lfloor16L/n\rfloor$. Uniformly over the indicated range of $L$,
$\xi_{n,L}\le1/100$ for all sufficiently large $n$. The resulting
$h\in\mathcal W_K$ is bounded in $[0,1]$ and obeys
\[
 h(0)-\frac{1}{n^2}\sum_{i,j}h(E_{ij})
 \ge \frac{1/16-2\xi_{n,L}}{1+2\xi_{n,L}}
 \ge\frac{1}{24}>\frac{1}{32}.
\]
Lemma~\ref{lem:collisiontest} forces $K\ge c_0 n^{2/3}$. On the other
hand, $K\le16a n^{2/3}\le(c_0/2)n^{2/3}$, a contradiction. Increase
$n_0$ to cover the large-$n$ requirements of both lemmas.
\end{proof}

\begin{corollary}[Average-case hardness]\label{cor:average}
The distributional assertion of Theorem~\ref{thm:strong} holds.
\end{corollary}
\begin{proof}
Let $p$ be the probability that the algorithm outputs \emph{equal}, and
set $a_1=\E_{P_\Yes}p$ and $b_1=\E_{P_\No}p$. Under the balanced
distribution its success probability is $(a_1+1-b_1)/2$, so success
at least $2/3$ gives $a_1-b_1\ge1/3$. The acceptance function is
bounded on all inputs and has degree at most twice the worst-case
query count $T$, by Lemma~\ref{lem:polynomial}, including its
finite-history argument for adaptive algorithms. Thus
$s=2p-1\in V_{2T}$ has $\norm s_\infty\le1$
and
\[
 \lambda_0(s)=a_1-b_1\ge1/3,
\]
contradicting Theorem~\ref{thm:seed} if $2T\le a n^{5/3}$.
This proves $T=\Omega(n^{5/3})$ without amplifying average success
pointwise.
\end{proof}

\subsection{An exact finite dual witness}\label{sec:dual}
We use the assignment notation of Section~\ref{sec:framework}; the empty
assignment is included throughout.

For $0\le\ell\le3n^2$, consider the finite linear program
\begin{equation}\label{eq:LP}
 \begin{aligned}
 \tau_\ell=\min_{u_z,v_z\ge0}\quad&\sum_{z\in\Omega}(u_z+v_z)\\
 \text{subject to}\quad&
 \sum_{z\sim\alpha}(u_z-v_z)
       =\sum_{z\sim\alpha}\lambda_0(z)
 \quad\text{for every }|\alpha|\le\ell.
 \end{aligned}
\end{equation}

\begin{lemma}[Exact norm extension]\label{lem:LP}
The optimum is attained, and
\begin{equation}\label{eq:LPdual}
 \tau_\ell=\sup_{p\in V_\ell,\ \norm p_\infty\le1}|\lambda_0(p)|.
\end{equation}
Moreover $\tau_0=0$, $\tau_{3n^2}=1$, and $\tau_\ell$ is nondecreasing.
\end{lemma}
\begin{proof}
The Jordan parts of $\lambda_0$ give a feasible point of value one;
the feasible objective sublevel set at one is compact, so the optimum
exists. With free dual variables $y_\alpha$, put
$p(z)=\sum_{|\alpha|\le\ell}y_\alpha\one[z\sim\alpha]$.
The two dual inequalities at $z$ are precisely $-1\le p(z)\le1$,
and the objective is $\lambda_0(p)$. Lemma~\ref{lem:degree} and finite
LP strong duality give the supremum without the absolute value. The
feasible set of $p$ is symmetric under $p\mapsto-p$, which gives
\eqref{eq:LPdual}. At degree zero the only constraint is total mass;
it is satisfied by $u=v=0$ because $\lambda_0(1)=0$. At full degree,
the constraint for the complete assignment associated with each input
$z$ forces $u_z-v_z=\lambda_0(z)$, so every feasible objective is at
least $\norm{\lambda_0}_1=1$; the Jordan decomposition attains one.
Adding constraints proves monotonicity.
\end{proof}

Define the integer
\begin{equation}\label{eq:Ln}
 L_n=\max\{\ell\in\{0,\ldots,3n^2\}:\tau_\ell\le1/16\}.
\end{equation}
The dependence of $L_n$ on the finite domain $\Omega$ is suppressed in
the notation. It is well-defined and smaller than $3n^2$. Theorem~\ref{thm:seed}
implies $L_n\ge\lfloor a n^{5/3}\rfloor$ for all sufficiently large
$n$. Thus the recipe does not need the numerical constant hidden in the
imported collision lower bound as an input.

Choose an optimum of \eqref{eq:LP} for $\ell=L_n$, set $\sigma=u-v$,
and define
\begin{equation}\label{eq:dualmeasure}
 \lambda=\lambda_0-\sigma,\qquad
 \Lambda=\norm\lambda_1,\qquad \phi=\lambda/\Lambda.
\end{equation}
\begin{proposition}\label{prop:dual}
The signed measure $\phi$ satisfies
\[
 \norm\phi_1=1,\quad \phi(p)=0\ (p\in V_{L_n}),\quad
 \phi(f)\ge7/17.
\]
In particular $\phi(1)=0$, and its positive and negative parts both
have total mass $1/2$.
\end{proposition}
\begin{proof}
The LP gives $\norm\sigma_1\le1/16$. Its constraints say that $\sigma$
and $\lambda_0$ agree on every assignment indicator of size at most
$L_n$; Lemma~\ref{lem:degree} extends this equality to all of
$V_{L_n}$. Thus $\lambda$ annihilates that space, and
\[
 \Lambda\le17/16,\qquad
 \lambda(f)\ge1/2-1/16=7/16.
\]
In particular $\Lambda>0$, and normalization gives the correlation
bound. The empty-assignment constraint gives total mass zero, from which
the final assertion follows.
\end{proof}

\subsection{The negative-weight adversary matrix}\label{sec:adv}
We specify the adversary, check the assignment-isometry conversion
\cite{belovs}, and deduce the general-input adversary bound.

For disjoint sets $X$ of YES inputs and $Y$ of NO inputs, the rectangular
negative-weight adversary value is
\[
 \Adv(X,Y)=\sup_\Gamma\left\{\norm\Gamma:
              \norm{\Gamma\circ\Delta_t}\le1\text{ for every }t\right\},
 \qquad (\Delta_t)_{x,y}=\one[x_t\ne y_t].
\]
Here $\Gamma$ is real, has rows $X$ and columns $Y$, $\circ$ is the
entrywise product, and norms are Euclidean operator norms. For a total
function we write $\Adv(f)=\Adv(f^{-1}(1),f^{-1}(0))$. The
general adversary theorem gives bounded-error query complexity
$\Omega(\Adv(X,Y))$ for partial functions over finite input alphabets
\cite{hls,lmrrs}; the nonbinary filtering convention used below is also
spelled out in \cite[Proposition 4]{belovs}. This agrees
with the symmetric formulation by putting $\Gamma$ and $\Gamma^\T$
in opposite off-diagonal blocks; the operator norm and all filtered
norms are unchanged.
The lower-bound argument also allows arbitrary Hilbert-space workspace:
its progress function uses only finitely many input-pair inner products,
and its per-query estimate uses
$\norm{M\otimes I_{\mathcal H}}=\norm M$ for finite matrices $M$.
Together with the finite-label simulation in Section~\ref{sec:model},
this justifies its use on finite restrictions of an infinite ring.

Set $\pi_+=2\phi^+$ and $\pi_-=2\phi^-$. These are probability
measures on $\Omega$. For every assignment $\alpha$ of size at most
$L_n$, the identity $\phi(\one[\,\cdot\sim\alpha])=0$ gives
$\pi_+(\{z:z\sim\alpha\})=\pi_-(\{z:z\sim\alpha\})$. Put
$m=\lfloor L_n/2\rfloor$; assume $n$ is
large enough that $m\ge1$. For $0\le k\le m$ define matrices with
rows indexed by $z\in\Omega$ and columns by assignments of size at
most $k$:
\begin{equation}\label{eq:Vk}
 (V_k^\pm)_{z,\alpha}=\sqrt{\pi_\pm(z)}\one[z\sim\alpha].
\end{equation}
Products of two assignment indicators vanish when inconsistent and
otherwise are assignment indicators of size at most $2k\le L_n$.
Consequently
\[
 G_k=(V_k^+)^*V_k^+=(V_k^-)^*V_k^-.
\]
Use the Moore--Penrose pseudoinverse to set
\begin{equation}\label{eq:Wk}
 W_k=V_k^+G_k^\dagger(V_k^-)^*,\qquad
 \widetilde\Gamma=\sum_{k=0}^{m-1}W_k.
\end{equation}
All these matrices are real; the adjoint notation is retained for
convenience. The positive and negative spaces are two copies of
$\R^{\Omega}$. Inputs with zero $\pi_+$ mass give zero rows, and
inputs with zero $\pi_-$ mass give zero columns, so no division by a
possibly zero probability is involved.

\begin{proposition}[Adversary conversion bounds]\label{prop:conversion}
The matrix in \eqref{eq:Wk} satisfies
\[
 \norm{\widetilde\Gamma}=m,\qquad
 \widetilde\Gamma\sqrt{\pi_-}=m\sqrt{\pi_+},\qquad
 \norm{\widetilde\Gamma\circ\Delta_t}\le2
 \quad\text{for every entry coordinate }t.
\]
For subsets $X,Y\subseteq\Omega$ with
$\vartheta=\pi_+(X)-\pi_-(\Omega\setminus Y)>0$,
\[
 \norm{\widetilde\Gamma[X,Y]}\ge m\vartheta/2.
\]
Here brackets denote restriction to the indicated rows and columns.
\end{proposition}
\begin{proof}
We specialize the construction in \cite[Theorem 15]{belovs} and give
the required norm estimates directly. All source numbering refers to
the published TQC version. Its hypotheses are equality of assignment
probabilities through size $2m$ on two finite-alphabet probability spaces.
Here they hold because $\pi_\pm=2\phi^\pm$ are probability measures
and $2m\le L_n$.
The possibly different coordinate alphabets may be embedded in one
finite label set; coordinate inequalities and assignment moments
are unchanged.

The common-Gram identity above identifies our
pseudoinverse formula with the source's assignment isometry:
\[
 W_kV_k^-c=V_k^+G_k^\dagger G_kc=V_k^+c,
 \qquad W_k|_{(\operatorname{ran}V_k^-)^\perp}=0.
\]
Indeed, $\ker V_k^+=\ker V_k^-=\ker G_k$, and $G_k^\dagger G_k$ is
the orthogonal projection onto $(\ker G_k)^\perp$. Thus the displayed
identity holds even when $G_k$ is singular. It also shows that $W_k$ is
an isometry from $\operatorname{ran}V_k^-$ onto
$\operatorname{ran}V_k^+$ and is zero on the orthogonal complement.
Thus each $W_k$ is a partial isometry, and
$\norm{W_k}\le1$. For the empty assignment $\emptyset$ one has
$V_k^\pm e_\emptyset=\sqrt{\pi_\pm}$, so $W_k\sqrt{\pi_-}=\sqrt{\pi_+}$
for every $k$; summing over $k$ gives
$\widetilde\Gamma\sqrt{\pi_-}=m\sqrt{\pi_+}$. The triangle inequality
gives $\norm{\widetilde\Gamma}\le\sum_{k=0}^{m-1}\norm{W_k}\le m$,
whereas the displayed unit-vector identity gives the reverse
inequality. Hence $\norm{\widetilde\Gamma}=m$. These isometries are compatible: on
$\operatorname{ran}V_k^-$, both $W_k$ and $W_m$ send each assignment
vector to the corresponding positive vector. Thus $W_k$ is the
restriction of the common isometry $W_m$, extended by zero.
Spans of assignments of size at most $k$ equal
those of size exactly $k$ by summing extensions on unused coordinates
(there are enough because $k\le m<3n^2$); thus both conventions
give the same construction. Zero-probability rows and columns may
be omitted or padded with zeros.

This recovers Theorem 15(a) of \cite{belovs}. To verify the filtered
bound, let $P_k$ be the orthogonal projector onto
$\operatorname{ran}V_k^-$, so $W_k=W_mP_k$.
For a coordinate $t$ and $k\ge1$, let $Q_{k,t}$ project onto the span
of negative assignment vectors of size at most $k$ whose assignments
fix $t$, and set $Q_{0,t}=0$. Summing an assignment vector over all
possible values at $t$ shows that
\[
 P_{k-1}\le Q_{k,t}\le P_k\qquad(1\le k\le m),
\]
where the inequalities mean inclusion of ranges. Hence the projections
$P_k-Q_{k,t}$, $0\le k\le m-1$, have mutually orthogonal ranges.
The range of $Q_{k,t}$ is an orthogonal direct sum over the fixed
values of $t$. The isometry $W_m$ takes each summand to positive
assignment vectors supported on the same value. Thus
$W_mQ_{k,t}$ vanishes whenever its row and column disagree at $t$.
It follows that
\[
 B_t=W_m\sum_{k=0}^{m-1}(P_k-Q_{k,t})
\]
has norm at most one and agrees with $\widetilde\Gamma$ on all
disagreement entries. For a rectangular matrix $B$, let $\mathsf E_t(B)$
retain only entries whose row and column agree at coordinate $t$.
This is a block-diagonal compression between mutually orthogonal
coordinate-value subspaces, so $\norm{\mathsf E_t(B)}\le\norm B$.
Consequently
\[
 \norm{\widetilde\Gamma\circ\Delta_t}
 =\norm{B_t-\mathsf E_t(B_t)}\le2\norm{B_t}\le2.
\]
This is the norm-one representative of Theorem 15(b), equation (16),
and the nonbinary filtering estimate of Proposition 4 in \cite{belovs}.

For completeness, set
$a=\pi_+(X)$ and $b=\pi_-(\Omega\setminus Y)$, so
$a-b=\vartheta>0$. The restriction calculation is
\[
 \norm{\widetilde\Gamma[X,Y]}
 \ge m(\sqrt a-\sqrt b)\ge m\vartheta/2.
\]
Indeed, let $u=\sqrt{\pi_-}|_Y$. Since $b<1$, this vector is nonzero,
and $\norm u\le1$. Restricting
$\widetilde\Gamma\sqrt{\pi_-}=m\sqrt{\pi_+}$ to the rows in $X$ gives
\begin{align*}
 \norm{\widetilde\Gamma[X,Y]u}
 &\ge m\norm{\sqrt{\pi_+}|_X}
   -\norm{\widetilde\Gamma[X,\Omega\setminus Y]
                (\sqrt{\pi_-}|_{\Omega\setminus Y})}\\
 &\ge m\sqrt a-m\sqrt b.
\end{align*}
Dividing by $\norm u\le1$ proves the first inequality. The second is
$\sqrt a-\sqrt b=(a-b)/(\sqrt a+\sqrt b)\ge(a-b)/2$. This is the restriction step of
\cite[proof of Theorem 17]{belovs}, applied here to the finite-alphabet
matrix, and completes the specialization.
\end{proof}

\subsection{The singleton-residual strengthening}\label{sec:cor}
\begin{proof}[Proof of the adversary and promise assertions in Theorem~\ref{thm:strong}]
Set $X=f^{-1}(1)$, $Y=f^{-1}(0)$, and
$Y_1=\{AB-C=E_{ij}\text{ for some }i,j\}\subseteq Y$.
The correction $\sigma$ has total mass zero by the empty-assignment
constraint and satisfies $\norm\sigma_1\le\kappa=1/16$; hence its
positive and negative masses are each at most $\kappa/2$.
The seed has mass $1/2$ on $X$, is nonnegative there and on
$\Omega\setminus Y_1$, and is nonpositive on $Y_1$. Consequently
\begin{align*}
 \lambda^+(X)&\ge\lambda(X)=1/2-\sigma(X)\ge1/2-\kappa/2,\\
 \lambda^-(\Omega\setminus Y_1)&\le\sigma^+(\Omega\setminus Y_1)
       \le\kappa/2.
\end{align*}
Using $\pi_\pm=2\lambda^\pm/\Lambda$ and
$0<\Lambda\le1+\kappa$ gives
\[
 \pi_+(X)-\pi_-(\Omega\setminus Y_1)
 =\frac{2}{\Lambda}
   \bigl(\lambda^+(X)-\lambda^-(\Omega\setminus Y_1)\bigr)
 \ge\frac{1-2\kappa}{1+\kappa}=\frac{14}{17}.
\]
Proposition~\ref{prop:conversion} therefore makes
$\Gamma_1=\tfrac12\widetilde\Gamma[X,Y_1]$ a valid adversary:
the nonbinary filtered-norm bound two becomes one after scaling,
and $\norm{\Gamma_1}\ge7m/34$. The correction need not be supported
on the promise. Enlarging the NO set to all nonzero residuals
supported on one entry permits zero-column padding, which preserves
the operator norm and every filtered norm.

For general inputs define
\begin{equation}\label{eq:finalGamma}
 \Gamma=\frac{1}{2}\widetilde\Gamma[X,Y].
\end{equation}
Its filtered norms are at most one by the same proposition, and
$\Gamma[X,Y_1]=\Gamma_1$. Since restriction cannot increase operator
norm,
\begin{equation}\label{eq:advfinal}
 \Adv(f)\ge\norm\Gamma\ge\norm{\Gamma_1}\ge\frac{7m}{34}
     =\frac{7}{34}\left\lfloor\frac{L_n}{2}\right\rfloor
     =\Omega(n^{5/3}).
\end{equation}
Equations~\eqref{eq:seedweights}, \eqref{eq:LP}, \eqref{eq:Ln},
\eqref{eq:dualmeasure}, \eqref{eq:Vk}, \eqref{eq:Wk}, and
\eqref{eq:finalGamma}, together with restriction to $Y_1$, specify
every matrix used. The adversary theorem supplies the corresponding
query lower bounds. This proves the general-input and promise adversary
assertions; the distributional part was proved in
Corollary~\ref{cor:average}.
\end{proof}

\subsection{Adversary and promise bounds over unital rings}\label{sec:ring-strong}

We now transfer the finite witnesses to arbitrary nonzero unital rings.
No infinite-dimensional adversary theorem is needed.

\begin{proof}[Proof of Theorem~\ref{thm:main}: adversary bound]
All coordinate maps in the two encodings of Section~\ref{sec:rings}
are injective on their source alphabets. This is immediate in
characteristic zero. In~\eqref{iz:eq:ring-encoding}, the map $a\mapsto a1_R$
is injective on $\{0,\ldots,p-1\}$ because $p\le m$, and
$a\mapsto ae$ is injective because $e$ has order $p$.
Writing $\Phi$ for either triple encoding, for every coordinate $t$ we have
\[
 \one[\Phi(x)_t\ne\Phi(y)_t]=\one[x_t\ne y_t].
\]
Relabel the rows and columns of a source adversary matrix by $\Phi$.
Its operator norm and every filtered norm remain identical. Thus the
finite adversary witnesses themselves transfer, not merely the query
lower bounds.
Applying this preservation to the finite adversaries just constructed
proves $\Adv(\MPV_R)=\Omega(n^{5/3})$: use the integer restriction
in characteristic zero and the prime-field restriction in positive
characteristic. The constants are absolute, and every witness has
finite support, as required.
\end{proof}

\paragraph{Singleton residuals.}
Here $E_{ij}$ denotes the matrix with $1_R$ at $(i,j)$ and zeros elsewhere.
The characteristic-zero embedding preserves the promise residuals
$0$ and $E_{ij}$. In characteristic $m$,~\eqref{iz:eq:ring-residual}
instead takes a prime-field unit residual to $eE_{ij}$. Consequently the
same lower bounds hold for the ring promise
\[
 AB-C\in\{0\}\cup\{eE_{ij}:i,j\in[n]\}.
\]
When $m=p$ is prime, $e=1_R$, so this is the unit-singleton promise,
including for every positive-characteristic field. For composite $m$,
this reduction alone does not establish the promise with residual
$1_RE_{ij}$. For example, in $\Z/4\Z$ it uses $e=2$ and the encoding
$(A,B,C)\mapsto(\widehat A,2\widehat B,2\widehat C)$ of an
$\mathbb F_2$ instance; $e^2=0$ is harmless because only $B,C$ are scaled.

\paragraph{Other residual promises.}
Over the integers and fields, the unit-singleton theorem already implies
hardness under the sole restriction that the residual have at most a
specified positive number of nonzero entries, or rank at most one.
More generally, any residual promise containing zero and every $E_{ij}$
inherits the lower bound. This does not give the same conclusion when many errors
are required, or when the factors themselves must be sparse or low rank.
In composite characteristic, use $eE_{ij}$ as above.

\section{Rectangular verification and consequences}\label{sec:variants}

We extend the transfer method to rectangular products and record its
localization consequence.

\subsection{Rectangular products with a long inner dimension}\label{sec:rectangular}

Retaining the inner dimension while inspecting a smaller output block
yields more than padding a square hard instance.

\begin{corollary}[Square-output rectangular verification]\label{cor:rectangular}
Let $1\le s\le k$ and let $R$ be a fixed nonzero unital associative
ring. For entry-oracle matrices
\[
 A\in R^{s\times k},\qquad B\in R^{k\times s},\qquad
 C\in R^{s\times s},
\]
deciding whether $AB=C$ has bounded-error worst-case query complexity
\[
 Q_{1/3}=\Theta(ks^{2/3}).
\]
The lower bound has finite support and absolute constants, independent
of $R$. Over finite fields it is uniform in the field size; over the
integers it holds on
\[
 \mathcal X^{\mathrm{rect}}_{s,k,H}
 =I_H^{s\times k}\times I_H^{k\times s}
       \times J_{k,H}^{s\times s},\qquad H\ge H_k,
\]
uniformly in $H$. Choosing $H=H_k=2^{100k}$ gives $O(k)$ bits
per entry. The same finite-domain lower bounds hold for bounded
approximate coordinate degree.
\end{corollary}

\begin{proof}
We first prove the lower bound over a finite field and over the
integer restriction in the statement. Let $p$ be a globally
$[0,1]$-valued function of coordinate degree $d$ on the rectangular
domain that is within $1/3$ of the rectangular predicate on every
input of that domain.
Apply the majority amplifier $\operatorname{Maj}_{s_0}$ from the proof of
Proposition~\ref{prop:degree-transfer}. The resulting function $p_*$
has error at most $0.01$, remains globally in $[0,1]$, and has degree
at most $L=s_0d$.
If $L>k^{5/3}$, then already
$d>k^{5/3}/s_0\ge ks^{2/3}/s_0$, so assume $L\le k^{5/3}$.

Let $\pi$ project a square $k$-dimensional triple onto the first $s$
rows of its first factor, the first $s$ columns of its second factor,
and the upper-left $s$-by-$s$ block of its proposed product. Define
$P=p_*\circ\pi$. In the integer case, $\pi$ maps
$\mathcal X_{k,H}$ onto $\mathcal X^{\mathrm{rect}}_{s,k,H}$;
in the field case it maps the full square product domain onto the
full rectangular product domain. Consequently $P\in V_L$ and
$0\le P\le1$ on the entire square domain, not just on inputs used by
the residual distribution.

For $D\in\{0,1\}^{s\times s}$ let $\iota(D)$ be the $k$-by-$k$
matrix with upper-left block $D$ and zeros elsewhere. Independence
of the sampled entries gives the exact identity
\begin{equation}\label{eq:rectangular-average}
 (\mathcal R_kP)(\iota(D))
       =\E_{A,B}p_*(A,B,AB-D),
\end{equation}
where $\mathcal R_k$ denotes the square residual average at dimension
$k$, and on the right $A,B$ have the rectangular shapes in the
statement. Their entries are independent and uniform in the field,
or in $[-H,H]\cap\Z$, respectively. In the integer case all entries
of $AB-D$ lie in $J_{k,H}$, so every right-hand input belongs to the
stated product restriction.

Apply Theorem~\ref{ff:thm:transfer} or
Theorem~\ref{iz:thm:transfer} at dimension $k$, and then restrict its
output along $\iota$. For the field theorem also restrict each
remaining residual coordinate to $\{0,1\}$. Each term depending on
at most $K$ rows and $K$ columns retains this property under either
restriction, so the corresponding linear span is preserved.
Thus we obtain a real function $h_0\in\mathcal W_K$ on
$\{0,1\}^{s\times s}$, where
\[
 K=\lfloor16L/k\rfloor,
 \qquad
 \left|h_0(D)-\E_{A,B}p_*(A,B,AB-D)\right|
       \le\eta_k,\qquad \eta_k=e^{-c_*k/2}.
\]
For all sufficiently large $k$ the estimate is uniform in
$s\le k$, in the field size, and in $H\ge H_k$.
By~\eqref{eq:rectangular-average}, the averaged function is at least
$0.99$ at zero and at most $0.01$ at every nonzero Boolean residual.
For $\eta_k\le1/200$, normalization as in
Corollary~\ref{cor:normalize} gives
\[
 h=\frac{h_0+\eta_k}{1+2\eta_k}\in\mathcal W_K,
 \qquad 0\le h\le1,
 \qquad h(0)\ge0.98,
 \qquad h(D)\le0.02\quad(D\ne0).
\]
Lemma~\ref{lem:source}, with residual dimension $s$, gives
$K\ge c_1s^{2/3}$ for every $s\ge1$. Hence
\[
 16s_0d/k\ge K\ge c_1s^{2/3},
 \qquad d=\Omega(ks^{2/3}).
\]
The bounded range of dimensions excluded by the transfer threshold
is absorbed by reducing the absolute constant: the predicate is
nonconstant and therefore has degree and bounded-error query
complexity at least one. The proof of
Lemma~\ref{lem:polynomial} applies to the $2sk+s^2$ addressed entries,
so the coordinate-degree bound yields the query lower bound.
For an arbitrary fixed $R$, use the characteristic-zero embedding
or the asymmetric positive-characteristic encoding
\eqref{iz:eq:ring-encoding}. Their residual identity
\eqref{iz:eq:ring-residual} is valid for rectangular products as well,
and each encoded query uses a constant number of source queries.
Composition with either coordinatewise encoding cannot increase
coordinate degree. Thus both lower bounds transfer to the corresponding
finite restrictions over $R$.

For the upper bound, apply the stored-submatrix bound
\eqref{eq:walk-query-cost} with $t=s\le k$, obtaining $O(ks^{2/3})$
queries, including the direct-reading case $s<8$.
The exact cached check applies to every ring in the statement.
\end{proof}

This corollary settles the regime of square outputs with inner
dimension at least the output side. The upper bound extends: the walk
of Section~\ref{sec:rings} costs $O(kr+kt/\sqrt r)$ queries whenever
$1\le r\le\min\{k,t/2\}$, with bounded $t$ handled by direct reading.
Thus $O(ks^{2/3})$ queries suffice for all $s\le k^{3/2}$,
matching the hypothesis of \cite[Section~6.1]{bs}; only the
lower-bound argument uses $s\le k$. The corollary does not assert a
sharp bound for arbitrary $m$-by-$k$ times $k$-by-$p$ shapes.

\subsection{Locating an erroneous entry}

\begin{corollary}[Locating an error]\label{iz:cor:locate}
Over every fixed nonzero unital associative ring, the task of returning
\texttt{equal} when $AB=C$, and otherwise returning an index $(i,j)$ with
$(AB)_{ij}\ne C_{ij}$, has bounded-error worst-case query complexity
$\Theta(n^{5/3})$.
\end{corollary}
\begin{proof}
The lower bound follows from decision. For the upper bound, use the
rectangular-verification and binary-search idea of
Buhrman and \v Spalek~\cite{bs}.
For a $t$-by-$t$ output block with inner dimension $n$ and $t\le2n$,
the stored-submatrix bound~\eqref{eq:walk-query-cost}, with $k=n$,
gives $O(nt^{2/3})$ queries, including the direct-reading case $t<8$.

Pad the output to a square of power-of-two side less than $2n$,
using constant zero rows and columns. Test the whole output and return
\texttt{equal} if that test declares equality. Otherwise, recursively
test the four quadrants and retain one declared erroneous.
At depth $\ell$, make each test's error at most $2^{-\ell-8}$
by $O(\ell+1)$ repetitions, using fresh workspaces and randomness for
each test. Conditional on any preceding history, the next chosen
block therefore has the same worst-case error guarantee.
There are at most four tests per depth, so the total error probability is at most
$4\sum_{\ell\ge0}2^{-\ell-8}<1/3$, also for the adaptively chosen blocks.
If no quadrant is declared erroneous, return \texttt{equal}. At a leaf,
read its dot product exactly: return its index if it is wrong, and
\texttt{equal} otherwise.
The query cost, including this final $O(n)$ check, is
\[
 O\!\left(n^{5/3}\sum_{\ell\ge0}
       (\ell+1)2^{-2\ell/3}+n\right)=O(n^{5/3}).
\]
No false witness is output; all failures to locate a genuine error
are contained in the union of the verification-error events.
\end{proof}

\paragraph{Scope and limitations.}
All bounds in this paper concern exact whole-entry access. We do not
address approximate verification, bit-query complexity, noisy or
finite-precision access. The integer
construction uses $O(n)$-bit entries. Whether the same lower bound
holds on an integer restriction with $O(\log n)$ bits per entry,
or with all entries from some fixed finite subset of $\Z$ independent
of $n$, remains open.
Rectangular shapes outside
Corollary~\ref{cor:rectangular}, dependence on the number of wrong
entries, listing or correcting all errors, and nonunital rings are not
classified here. Ordinary products over $\Z$ or $\F_2$ and Boolean
OR--AND products are different problems: for the Boolean semiring the
cited works give an $O(n^{3/2})$ upper bound and a
$\widetilde\Omega(n^{19/18})$ lower bound, where the tilde suppresses
polylogarithmic factors \cite{bs,childskimmelkothari,kotharinayak}.
None of our reductions above covers Boolean or min-plus semirings, or stronger row,
matrix-vector, or block-encoding access. \\

\noindent {\bf Use of AI}: The author started with this prompt to solve the {\em finite fields case} of matrix-product verification: ``Use polynomial method. Average degree-\(L\) acceptance polynomial over random matrix factors and restrict its residual Fourier spectrum to \(O(L/n)\) active rows and columns. Use element-distinctness hardness to force it to \(\Omega(n^{2/3})\) and derive \(L=\Omega(n^{5/3})\)''. ChatGPT generated an outline. The author fixed some missing gaps and iteratively verified and expanded the proofs with ChatGPT and prompted it to work out the details of the adversary bounds and also apply the techniques to other input types and variants of the {\em matrix-product verification problem}. The author is solely responsible for the correctness of the proofs.


\begin{thebibliography}{99}
\raggedright
\bibitem{aaronsonshi}
Scott Aaronson and Yaoyun Shi.
Quantum lower bounds for the collision and the element distinctness problems.
\emph{Journal of the ACM}, 51(4):595--605, 2004.
\href{https://doi.org/10.1145/1008731.1008735}{doi:10.1145/1008731.1008735}.

\bibitem{ahl}
Iskander Aliev, Martin Henk, and Eva Linke.
Integer points in knapsack polytopes and $s$-covering radius.
\emph{Electronic Journal of Combinatorics}, 20(2), Paper P42, 2013.
\href{https://doi.org/10.37236/2887}{doi:10.37236/2887}.

\bibitem{ambainis}
Andris Ambainis.
Polynomial degree and lower bounds in quantum complexity: Collision and
element distinctness with small range.
\emph{Theory of Computing}, volume 1, pages 37--46, 2005.
\href{https://doi.org/10.4086/toc.2005.v001a003}{doi:10.4086/toc.2005.v001a003}.

\bibitem{ambwalk}
Andris Ambainis.
Quantum walk algorithm for element distinctness.
\emph{SIAM Journal on Computing}, 37(1):210--239, 2007.
\href{https://arxiv.org/abs/quant-ph/0311001}{arXiv:quant-ph/0311001}.

\bibitem{ball}
Keith Ball.
Cube slicing in $\R^n$.
\emph{Proceedings of the American Mathematical Society}, 97(3):465--473, 1986.
\href{https://doi.org/10.1090/S0002-9939-1986-0840631-0}{doi:10.1090/S0002-9939-1986-0840631-0}.

\bibitem{beals}
Robert Beals, Harry Buhrman, Richard Cleve, Michele Mosca, and Ronald de Wolf.
Quantum lower bounds by polynomials.
\emph{Journal of the ACM}, 48(4):778--797, 2001.
\href{https://arxiv.org/abs/quant-ph/9802049}{arXiv:quant-ph/9802049}.

\bibitem{belovs}
Aleksandrs Belovs.
A direct reduction from the polynomial to the adversary method.
In \emph{19th Conference on the Theory of Quantum Computation,
Communication and Cryptography (TQC 2024)}, LIPIcs 310, Article 11, 2024.
\href{https://doi.org/10.4230/LIPIcs.TQC.2024.11}{doi:10.4230/LIPIcs.TQC.2024.11}.
See also \href{https://arxiv.org/abs/2301.10317}{arXiv:2301.10317}.

\bibitem{bs}
Harry Buhrman and Robert \v Spalek.
Quantum verification of matrix products.
In \emph{Proceedings of the Seventeenth Annual ACM--SIAM Symposium on
Discrete Algorithms (SODA)}, pages 880--889, 2006.
\href{https://arxiv.org/abs/quant-ph/0409035}{arXiv:quant-ph/0409035}.

\bibitem{bunthaler}
Mark Bun and Justin Thaler.
Dual polynomials for collision and element distinctness.
\emph{Theory of Computing}, 12(16):1--34, 2016.
\href{https://doi.org/10.4086/toc.2016.v012a016}{doi:10.4086/toc.2016.v012a016}.

\bibitem{childskimmelkothari}
Andrew M. Childs, Shelby Kimmel, and Robin Kothari.
The quantum query complexity of read-many formulas.
In \emph{Algorithms---ESA 2012}, LNCS 7501, pages 337--348. Springer, 2012.
\href{https://doi.org/10.1007/978-3-642-33090-2_30}{doi:10.1007/978-3-642-33090-2\_30}.

\bibitem{freivalds}
R\=usi\c n\v s Freivalds.
Fast probabilistic algorithms.
In \emph{Mathematical Foundations of Computer Science (MFCS)},
LNCS 74, pages 57--69. Springer, 1979.
\href{https://doi.org/10.1007/3-540-09526-8_5}{doi:10.1007/3-540-09526-8\_5}.

\bibitem{hls}
Peter H\o yer, Troy Lee, and Robert \v Spalek.
Negative weights make adversaries stronger.
In \emph{Proceedings of the Thirty-Ninth Annual ACM Symposium on Theory
of Computing (STOC)}, pages 526--535, 2007.
\href{https://doi.org/10.1145/1250790.1250867}{doi:10.1145/1250790.1250867}.

\bibitem{hoeffding}
Wassily Hoeffding.
Probability inequalities for sums of bounded random variables.
\emph{Journal of the American Statistical Association}, 58(301):13--30, 1963.
\href{https://doi.org/10.1080/01621459.1963.10500830}{\nolinkurl{doi:10.1080/01621459.1963.10500830}}.

\bibitem{itakura}
Yuki Kelly Itakura.
Quantum algorithm for commutativity testing of a matrix set.
MMath essay, University of Waterloo, 2005.
\href{https://arxiv.org/abs/quant-ph/0509206}{arXiv:quant-ph/0509206}.

\bibitem{kotharinayak}
Robin Kothari and Ashwin Nayak.
Quantum algorithms for matrix multiplication and product verification.
In Ming-Yang Kao, editor, \emph{Encyclopedia of Algorithms},
pages 1673--1677. Springer, 2016.
\href{https://doi.org/10.1007/978-1-4939-2864-4_303}{doi:10.1007/978-1-4939-2864-4\_303}.

\bibitem{lmrrs}
Troy Lee, Rajat Mittal, Ben W. Reichardt, Robert \v Spalek, and Mario Szegedy.
Quantum query complexity of state conversion.
In \emph{Proceedings of the Fifty-Second IEEE Symposium on Foundations
of Computer Science (FOCS)}, pages 344--353, 2011.
\href{https://doi.org/10.1109/FOCS.2011.75}{doi:10.1109/FOCS.2011.75}.

\bibitem{mnrs}
Fr\'ed\'eric Magniez, Ashwin Nayak, J\'er\'emie Roland, and Mikl\'os Santha.
Search via quantum walk.
\emph{SIAM Journal on Computing}, 40(1):142--164, 2011.
\href{https://doi.org/10.1137/090745854}{doi:10.1137/090745854}.

\bibitem{mr}
James Melbourne and Cyril Roberto.
Quantitative form of Ball's cube slicing in $\R^n$ and equality cases
in the min-entropy power inequality.
\emph{Proceedings of the American Mathematical Society}, 150(8):3595--3611, 2022.
\href{https://doi.org/10.1090/proc/15944}{doi:10.1090/proc/15944}.
See also \href{https://arxiv.org/abs/2109.03946}{arXiv:2109.03946}.

\bibitem{mw}
Giacomo Micheli and Violetta Weger.
On rectangular unimodular matrices over the algebraic integers.
\emph{SIAM Journal on Discrete Mathematics}, 33(1):425--437, 2019.
\href{https://doi.org/10.1137/18M1177093}{doi:10.1137/18M1177093}.
See also \href{https://arxiv.org/abs/1803.08785}{arXiv:1803.08785}.

\bibitem{schwartz}
Jacob T. Schwartz.
Fast probabilistic algorithms for verification of polynomial identities.
\emph{Journal of the ACM}, 27(4):701--717, 1980.
\href{https://doi.org/10.1145/322217.322225}{doi:10.1145/322217.322225}.

\bibitem{spalekszegedy}
Robert \v Spalek and Mario Szegedy.
All quantum adversary methods are equivalent.
\emph{Theory of Computing}, 2(1):1--18, 2006.
\href{https://doi.org/10.4086/toc.2006.v002a001}{doi:10.4086/toc.2006.v002a001}.

\bibitem{szegedy}
Mario Szegedy.
Quantum speed-up of Markov chain based algorithms.
In \emph{Proceedings of the Forty-Fifth IEEE Symposium on Foundations
of Computer Science (FOCS)}, pages 32--41, 2004.
\href{https://doi.org/10.1109/FOCS.2004.53}{doi:10.1109/FOCS.2004.53}.

\end{thebibliography}
\end{document}